\documentclass[11pt,a4paper]{article}

\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{geometry}
\usepackage{booktabs,lmodern}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,
  citecolor=green!35!black,urlcolor=blue!50!black]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}

\newcommand{\F}{\mathbb F}

\newcommand{\cA}{\mathcal A}

\DeclareMathOperator{\Norm}{N}
\newcommand{\A}{\mathbb A}
\newcommand{\PP}{\mathbb P}
\newcommand{\M}{\mathcal M}
\newcommand{\cL}{\mathcal L}
\newcommand{\cE}{\mathcal E}
\newcommand{\cF}{\mathcal F}
\newcommand{\cS}{\mathfrak S}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\hc}{H_{\mathrm c}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\cJ}{\mathcal J}
\newcommand{\cK}{\mathcal K}
\newcommand{\cH}{\mathcal H}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\bK}{\mathbf K}

\hypersetup{pdftitle={A uniform Bateman-Horn formula and Mobius correlations over Fq[T]},
pdfauthor={Huixi Li and Junfeng Li},pdfsubject={Simultaneous prime values and Mobius correlations}}
\title{A uniform Bateman--Horn formula and\\
M\"obius correlations over $\F_q[T]$}
\author{Huixi Li\thanks{School of Mathematical Sciences and LPMC,
Nankai University, Tianjin, China.\\
E-mail\quad \href{mailto:lihuixi@nankai.edu.cn}{lihuixi@nankai.edu.cn}}
\and Junfeng Li\thanks{School of Mathematical Sciences and LPMC,
Nankai University, Tianjin, China.\\
E-mail\quad \href{mailto:junfengli.math@gmail.com}{junfengli.math@gmail.com}}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
Let $P_1,\ldots,P_t\in\F_q[T][Z]$ be primitive over $\F_q[T]$
and irreducible, separable and pairwise nonassociate over $\F_q(T)$.
Put $g_j=\deg_Z P_j>0$ and $g=\sum_j g_j$.
For fixed $q$ sufficiently large in terms of $g$ and fixed $P_j$,
we prove that the number of monic $f\in\F_q[T]$ of degree $d$ for which
all $P_j(T,f)$ are irreducible is asymptotic to
\begin{equation*}
 \frac{q^d}{d^t\prod_jg_j}
 \prod_\pi\frac{1-\rho(\pi)/|\pi|}{(1-1/|\pi|)^t}
 \qquad(d\to\infty).
\end{equation*}
Here $\pi$ runs over monic primes in order of degree,
$|\pi|=q^{\deg\pi}$ and $\rho(\pi)$ counts the roots of
$\prod_j P_j$ modulo $\pi$. This holds in every characteristic,
including over sufficiently large prime fields.
We also prove a power saving for products of M\"obius functions
of some of the values subject to the irreducibility of the others.
Both results follow from an estimate for M\"obius sums over
divisors of prescribed degrees.
\end{abstract}



\section{Introduction}

Bateman and Horn~\cite{BH} conjectured in 1962 an asymptotic
formula for the number of integers at which several irreducible
polynomials take prime values. We consider the corresponding
problem over $\F_q[T]$, where $q$ is a power of a prime $p$.
We evaluate polynomials in $\F_q[T][Z]$ at $Z=f(T)$, where
$f$ is monic of degree $d$. We allow $q$ to remain fixed as
$d$ tends to infinity.

For constant coefficients Pollack~\cite[Conjecture 2]{PollackH}
and~\cite[Conjecture 1]{Pollack} formulated a uniform conjecture
as $q^d$ tends to infinity. The polynomials may vary subject
to a bound on the sum of their degrees and the absence of a fixed
prime divisor. For sufficiently large fixed $q$ he proved
that simultaneous prime values occur infinitely
often~\cite[Theorem 2]{PollackH}. For polynomials
with coefficients in $\F_q[T]$, Bender and Wittenberg~\cite[Theorem 1.1]{BW}
obtained simultaneous prime values at linear arguments after
extending the field of constants, under hypotheses on the
curves and the characteristic. For a count under geometric
hypotheses see Bary-Soroker and Jarden~\cite[Theorem C]{BJ},
who allow only one polynomial in characteristic two.

When $d$ is fixed and $q$ tends to infinity,
Pollack~\cite[Theorem 2]{Pollack} proved the asymptotic for
constant coefficients if $(q,2d)=1$.
Bary-Soroker~\cite[Theorem 1.4]{BSI} removed this restriction
except that $d$ must be odd in characteristic two.
In odd characteristic Bender and Pollack~\cite[Theorems 1.1 and 1.3]{BP}
treated Goldbach representations and prime pairs, and
Bary-Soroker~\cite[Theorem 1.1]{BS} treated tuples of distinct
shifts. Bank and Bary-Soroker~\cite[Theorem 1.1]{Bank} treated
distinct primitive linear forms of bounded height in short
intervals for odd $q$.
For coefficients in $\F_q[T]$, Entin~\cite[Theorems 1.1--1.4]{Entin}
allowed the leading coefficient of the argument to vary.
For monic arguments, Benbenishty Shpilka~\cite[Theorem 1.6]{Shpilka}
gave an explicit error term under monicity and slope conditions.
For the distribution of Frobenius in hyperplane sections of
curves in the same limit, see Entin~\cite[Theorem 1]{EntinH}.

For fixed $q$, B.~Conrad, K.~Conrad and Gross~\cite[Conjecture 6.2 and Remark 6.3]{CCG}
identified an obstruction to the expected asymptotic in the
inseparable case and explained why one expects no such correction
in the separable case. Sawin and Shusterman~\cite[Conjecture 1.1 and Theorem 1.2]{SS}
formulated the conjecture for monic arguments and a single
separable irreducible polynomial monic in $Z$. In 2022 they
proved it for quadratics when the characteristic $p$ is odd
and $q>2^{10}3^2e^2p^4$. For $p$ odd and $0<\delta\le1$,
their Theorem~8.1 gives a power saving for irreducible $Z^2+A$,
uniformly over $A\in\F_q[T]$ of degree at most $2d(1-\delta)$,
when $q$ is sufficiently large in terms of $p$ and $\delta$.

For prime pairs and Goldbach representations the known bounds
on $q$ are much smaller than ours.
Sawin and Shusterman~\cite[Theorem 1.1 and Remark 1.2]{SST}
proved the twin prime conjecture for odd $p$ and $q>685090p^2$
and observed that their proof also gives a Goldbach theorem.
For fixed odd $q>10^{200}$, Gou, Wang and Xu~\cite[Theorems 1.5 and 1.6]{GWX}
obtained a saving of $1/24$ in the exponent in both von Mangoldt
sums, uniformly in the shift or target.
For other bounds in odd characteristic see
Tong~\cite[Theorem 1.1]{Tong} and Lichtman~\cite[Theorem 1]{Lichtman}.
In characteristic two, results for fixed and varying shifts
are announced in \cite{Conn,Switch,Binary,Du}. In particular,
Du~\cite[Theorems 1.1 and 1.2]{Du} treats every fixed even $q$
under admissibility conditions. For summands of consecutive
degrees see Chen~\cite[Theorems 1.1 and 1.2]{Chen}.

In their proof for prime pairs, Gou, Wang and Xu~\cite[Sections 1.5 and 7]{GWX}
pass from a discriminant complement to a resultant complement.
They use the sieve of Das and Howe~\cite[Theorem 6.4.1(2)]{DH}
and draw on the work of Anderson, Chow, Dietmann, Hokken, Koymans,
Lemke Oliver, Sawin and Shusterman~\cite{ACD} on twisted Chowla sums.
They also suggest studying more general polynomial sequences.

We treat systems of arbitrary prescribed degrees.
For polynomials $P_1,\ldots,P_t\in\F_q[T][Z]$, the lower bound on $q$
and the saving in the exponent depend only on
$\sum_{j=1}^t\deg_Z P_j$. In particular, we obtain the asymptotic
in Pollack's conjecture for constant coefficients when both $q$ and $d$
are sufficiently large in terms of this sum. We also allow several
simultaneous prime conditions in sums of M\"obius functions.

\subsection{Simultaneous prime values and M\"obius correlations}

For $m\ge0$ let $\M_m$ be the set of monic polynomials of degree
$m$ in $\F_q[T]$. For a monic irreducible $\pi$ put $|\pi|=q^{\deg\pi}$.
Let $\Lambda_q(F)=\deg\pi$ if $F$ is a nonzero constant times
a positive power of $\pi$, and put $\Lambda_q(F)=0$ otherwise.
We use prime and irreducible interchangeably for polynomials,
allowing any nonzero leading coefficient.
We extend the M\"obius function $\mu$ to all polynomials by
invariance under multiplication by nonzero constants and by
setting $\mu(0)=0$.

Let $\mathbf P=(P_1,\ldots,P_t)$ be a nonempty tuple with
\begin{equation*}
 P_j(T,Z)=\sum_{i=0}^{g_j}a_{ji}(T)Z^i\in\F_q[T][Z],
 \qquad g_j=\deg_Z P_j\ge1 .
\end{equation*}
Put
\begin{equation*}
 P=\prod_j P_j,\qquad g=\sum_j g_j,\qquad r=\max(3,g),
 \qquad P_j(f)=P_j(T,f(T)).
\end{equation*}
With $\deg 0=-\infty$ define
\begin{equation*}
 n_j=\max_i(\deg_T a_{ji}+i\cdot d),\quad n=\sum_j n_j,\quad
 \Delta=n-gd,\quad
 \eta=\frac{1}{1000r^4}.
\end{equation*}
Thus $n_j$ and $n$ are the degrees of $P_j$ and $P$, respectively,
with weights $1,d$ on $T,Z$. Since $n_j\ge g_jd$, the quantity
$\Delta$ measures how much the coefficients increase the total
weighted degree above $gd$. We bound this excess to obtain
estimates uniform in $\mathbf P$. The first two theorems
save a factor $q^{\eta d}$ over the scale $q^d$ in the weighted sums.

We assume throughout that $P$ has $g$ distinct roots over
$\overline{\F_q(T)}$. When the $P_j$ are irreducible over
$\F_q(T)$, this condition amounts
to separability and pairwise nonassociation over $\F_q(T)$.

For each monic irreducible
$\pi$ let $\rho(\pi)$ be the number of roots of $P(T,Z)$
modulo $\pi$. Define
\begin{equation*}
 \cS(\mathbf P)=\prod_{\pi}
 \frac{1-\rho(\pi)/|\pi|}{(1-1/|\pi|)^t},
\end{equation*}
where the product is taken in order of increasing degree.
If all $P_j$ are primitive then $\rho(\pi)\le g$, so each factor is
positive under our lower bound on $q$.

The degree of $P_j(f)$ can be smaller than $n_j$ when some
terms of highest degree cancel. To account for this, give
$\F_q((T^{-1}))$ its absolute value $|T|=q$ and the ball
\begin{equation*}
 \Omega_d=T^d+T^{d-1}\F_q[[T^{-1}]]
\end{equation*}
the restriction $\mu_d$ of additive Haar measure, normalized
to give $\Omega_d$ mass one. Define
\begin{equation*}
 w(y)=
 \begin{cases}
 1/\log_q |y|&\text{if }|y|>1,\\
 0&\text{if }|y|\le1 ,
 \end{cases}
 \qquad
 I_d(\mathbf P)=\int_{\Omega_d}\prod_j w(P_j(T,x))\,d\mu_d(x).
\end{equation*}
We write $[T^m]F$ for the coefficient of $T^m$ in a polynomial
or Laurent series $F$, and similarly for other variables. Put
\begin{equation*}
 b_j^*=[T^{n_j}]P_j(T,T^d).
\end{equation*}
Every $x\in\Omega_d$ has leading term $T^d$, so
$[T^{n_j}]P_j(T,x)=b_j^*$. If all $b_j^*$ are nonzero, then
$|P_j(T,x)|=q^{n_j}$ throughout $\Omega_d$ and
$I_d(\mathbf P)=1/\prod_j n_j$. For a fixed tuple this holds
for all sufficiently large $d$, since only the term
$a_{j,g_j}(T)Z^{g_j}$ then has weight $n_j$.

When the coefficients vary, cancellation of the leading terms
can affect the second term in the asymptotic formula. For
$t=1$ and $P_1=Z-T^d$ we have $\cS(\mathbf P)=1$ and
\begin{equation*}
 I_d(\mathbf P)=(q-1)\sum_{m=1}^{d-1}\frac{q^{m-d}}{m}
 =\frac1d+\frac{q}{q-1}\frac1{d^2}+O(d^{-3}).
\end{equation*}

Put
\begin{equation*}
 q_0(g)=(6r^2+2)^{6000r^5}.
\end{equation*}

\begin{theorem}\label{thm:main}
Let $P_1,\ldots,P_t$ be primitive over $\F_q[T]$ and irreducible,
separable and pairwise nonassociate over $\F_q(T)$. Fix $g$ and
let $d$ be sufficiently large in terms of $g$. Suppose that
\begin{equation}\label{eq:params}
 q\ge q_0(g),\qquad \Delta\le \frac{d}{160r^2}.
\end{equation}
Then $\cS(\mathbf P)$ converges to a positive number.
Uniformly in $q$ and $\mathbf P$ we have
\begin{align*}
 \sum_{f\in\M_d}\prod_j\Lambda_q(P_j(f))
   &=q^d\cS(\mathbf P)+O_g(q^{(1-\eta)d}),\\
 \#\{f\in\M_d\mid P_j(f)\text{ irreducible for all }j\}
   &=q^d\cS(\mathbf P)I_d(\mathbf P)
     +O_g\left(q^{(1-\eta)d}/d^t\right).
\end{align*}
Moreover,
\begin{equation*}
 |\log\cS(\mathbf P)|\ll_g 1+\log\log d,\qquad
 I_d(\mathbf P)=\frac{1+O_g(1/d)}{\prod_j n_j}.
\end{equation*}
\end{theorem}

The implied constants and the lower bound on $d$ depend only on $g$.
Since $n_j\asymp_g d$ and $\cS(\mathbf P)\gg_g(\log d)^{-C_g}$
for some $C_g>0$, both main terms dominate their errors uniformly.
For fixed $q\ge q_0(g)$ and a fixed tuple, we have
$n_j=g_jd+\deg a_{j,g_j}$ once $d$ is sufficiently large
in terms of the tuple. Then $\Delta$ is constant, so the
number of simultaneous prime values is asymptotic to
\begin{equation*}
 \frac{\cS(\mathbf P)}{g_1\cdots g_t}\frac{q^d}{d^t}.
\end{equation*}

For prime tuples, fix $t$ and let $h_1,\ldots,h_t\in\F_q[T]$
be distinct polynomials of degree less than $d$. Taking
$P_j=Z+h_j$ gives $g=t$, $\Delta=0$ and $I_d(\mathbf P)=d^{-t}$.
Thus for $q\ge q_0(t)$ and $d$ sufficiently large in terms of
$t$, Theorem~\ref{thm:main} gives, uniformly in $q$ and the shifts,
\begin{equation*}
 \#\{f\in\M_d\mid f+h_j\text{ irreducible for all }j\}
 =\frac{q^d}{d^t}
 \left(\prod_\pi\frac{1-\nu(\pi)/|\pi|}{(1-1/|\pi|)^t}
       +O_t(q^{-\eta d})\right),
\end{equation*}
where $\nu(\pi)$ counts the distinct residues of the $h_j$
modulo $\pi$.

For a Goldbach variant, take $q\ge q_0(3)$ and $d$
sufficiently large. Let $N\in\M_{d+1}$ and
$0\ne h\in\F_q[T]$ with $\deg h<d$. To count representations
$N=f+F$ with $f\in\M_d$ and $f,f+h,F$ all irreducible,
apply Theorem~\ref{thm:main} to $Z,Z+h,N-Z$. The three degrees
are $d,d,d+1$, so $\Delta=1$ and $I_d(\mathbf P)=1/(d^2(d+1))$.
Since $N-Z$ and $Z-N$ have the same roots modulo every $\pi$,
the formula above holds uniformly in $h$ and $N$ with $t=3$,
$d^3$ replaced by $d^2(d+1)$ and $\nu(\pi)$ computed from
$0,h,-N$. We use $-N$ only to count residue classes, since
its degree is $d+1$.

The separability assumption in Theorem~\ref{thm:main} is essential.
For example, in characteristic three every finite factor for
$P_1=Z^3+T$ is one. If $4\mid d$, the discriminant of $f^3+T$
is $(-1)^{3d(3d-1)/2}=1$, which precludes irreducibility
in even degree. See B.~Conrad, K.~Conrad and
Gross~\cite[Examples 2.5 and 6.6]{CCG}.

The uniform estimate for the weighted sum also requires some
restriction on the coefficients. Take $P_1=Z+H$, where
$H=(\prod_{f\in\M_d} f)^2$. Then $\cS(\mathbf P)=1$, but
$P_1(f)=f(1+H/f)$ has two coprime nonconstant factors for
every $f\in\M_d$. Thus the weighted sum is zero.

Our second theorem gives cancellation in products of M\"obius
functions when the remaining polynomials are required to take
irreducible values. Here the $P_j$ may be reducible and may have
nonconstant content.

\begin{theorem}\label{thm:mixed}
Suppose that $P$ has $g$ distinct roots over $\overline{\F_q(T)}$.
Fix $g$ and let $d$ be sufficiently large in terms of $g$.
Assume \eqref{eq:params} and let $I$ be a nonempty subset of
$\{1,\ldots,t\}$ with complement $J$, possibly empty. Then uniformly in $q$
and $\mathbf P$ we have
\begin{align*}
 \sum_{f\in\M_d}\prod_{i\in I}\mu(P_i(f))
                 \prod_{j\in J}\Lambda_q(P_j(f))
   &\ll_g q^{(1-\eta)d},\\
 \sum_{\substack{f\in\M_d\\ P_j(f)\ \text{irreducible}\ (j\in J)}}
                 \prod_{i\in I}\mu(P_i(f))
   &\ll_g \frac{q^{(1-\eta)d}}{d^{|J|}} .
\end{align*}
\end{theorem}

When $J$ is empty, Theorem~\ref{thm:mixed} gives a Chowla
estimate. For fixed $d>1$ and $t\ge2$ distinct shifts of degree
less than $d$, Carmon and Rudnick~\cite[Theorem 1.1]{CR}
proved cancellation as odd $q$
tends to infinity, and Carmon~\cite[Theorem 1.1]{Carmon}
treated even $q$ for $d>2$. In the limit of large $d$,
Sawin and Shusterman~\cite[Theorem 1.3]{SST} proved Chowla's
conjecture for $t$ distinct shifts when $p$ is odd and
$q>e^2t^2p^2$. For a single separable polynomial of degree $g$
in $Z$, Sawin and Shusterman~\cite[Theorem 1.3 and Corollary 5.2]{SS}
obtained a power saving for odd $p$ and $q>4e^2g^2p^2$.
Their Theorem~5.1 also allows the coefficients to vary with $d$
under bounds on their degrees. For logarithmic averages of two
shifts with fixed nonzero difference over any fixed field, see
Klurman, Mangerel and Ter\"av\"ainen~\cite[Corollary 1.6]{KMT}.

For sufficiently large odd $q$, power savings are announced
for fixed shifts in \cite[Theorem 1.1]{Shift} and for
$\mu(f^m+h)$ in \cite[Theorem 1.1]{Power}, where $m\ge2$,
$p\nmid m$ and $h\in\F_q[T]$ is fixed and nonzero.
For results announced in characteristic two see
Conn~\cite[Theorem 1.1]{Conn}, Wang, Du and
Song~\cite[Theorem 1.1(i)]{WDS} and Du~\cite[Theorem 1.1]{DuC}.
Chen~\cite[Theorem 1.1 and Corollary 1.2]{ChenC} announces
cancellation for varying distinct shifts over every fixed field.

Sawin and Shusterman~\cite[Corollary 6.1]{SST} treated one
von Mangoldt weight and several M\"obius factors at linear forms
with monic coefficients subject to degree, coprimality and
distinctness conditions, for odd $p$ and $q$ sufficiently large
in terms of $p$ and the other parameters. They also proposed
restricting the argument of a
nonlinear polynomial to primes~\cite[after Theorem 1.3]{SS}.
For recent announcements with one prime condition see
Du~\cite[Theorem 1.1]{DuP} and \cite[Theorems 1.1 and 1.2(i)]{Weighted}.
Theorem~\ref{thm:mixed} allows several simultaneous prime
conditions, with nonlinear polynomials varying with $d$ in both
products.

\subsection{The divisor estimate}

For the divisor sums underlying Theorems~\ref{thm:main} and~\ref{thm:mixed}
we require only the distinct root condition on $P$. We first impose
\begin{equation}\label{eq:regular}
 \Delta\le \frac{d}{100r^2},\qquad
 b_j^*=[T^{n_j}]P_j(T,T^d)\ne0\quad(1\le j\le t).
\end{equation}
The larger upper bound on $\Delta$ allows us to fix some of the
leading coefficients of $f$ in Section~\ref{sec:infty}.
For a tuple $\bK=(K_1,\ldots,K_t)$ of integers with $1\le K_j\le n_j$,
put $K=\sum_j K_j$ and define
\begin{equation*}
 M_{\bK}=\sum_{f\in\M_d}\prod_j
 \left(\sum_{\substack{C_j\in\M_{K_j}\\ C_j\mid P_j(f)}}
 \mu(C_j)\right).
\end{equation*}
For $K\le d$ these sums can be evaluated by congruences.
In this range they need not exhibit cancellation, as
$M_{(1)}=-q^d$ for $P_1=Z$.

\begin{theorem}\label{thm:div}
Suppose that $P$ has $g$ distinct roots over $\overline{\F_q(T)}$.
Fix $g$, let $d$ be sufficiently large in terms of $g$, and
assume \eqref{eq:regular} and $q\ge q_0(g)$.
Then, uniformly in $q$, $\mathbf P$ and $\bK$ with
$1\le K_j\le n_j$ and $K>d$, we have
\begin{equation*}
 |M_{\bK}|\ll_g q^{(1-1/(800r^4))d}.
\end{equation*}
\end{theorem}

We remark that one may omit $b_j^*\ne0$ in \eqref{eq:regular}
with the same bound on $\Delta$ and the same saving. Fixing the first
$\lfloor d/(400r^4)\rfloor$ coefficients of $f$ below its leading term
reduces all but at most $g$ classes to the case of fixed degrees.
We give the details after Lemma~\ref{lem:balls}.

We explain how Theorem~\ref{thm:div} enters the proofs of
Theorems~\ref{thm:main} and~\ref{thm:mixed}. Assume first
\eqref{eq:regular}. Expanding each von Mangoldt weight by
M\"obius inversion gives a linear combination of the sums $M_{\bK}$.
In Theorem~\ref{thm:main} the terms with $K\le d$ give the main
term $q^d\cS(\mathbf P)$ of the weighted sum, up to an admissible
error. Theorem~\ref{thm:div} bounds the remaining terms.
In Theorem~\ref{thm:mixed} each M\"obius factor fixes $K_i=n_i\ge d$.
Thus $K>d$ unless there is just one linear polynomial with $n_1=d$.
In that case its values, divided by their common leading coefficient,
run through $\M_d$ and their M\"obius sum is zero for $d\ge2$.
Section~\ref{sec:infty} treats the possible changes of degree.

Theorem~\ref{thm:div} can fail for small $d$. Take
$q=3^{2a}$, $d=2$ and $P_1=Z^3+Z-T^2+1$. Then $\Delta=0$,
$b_1^*=1$ and $\partial P_1/\partial Z=1$.
For $f=T^2+uT+v$ with $u\ne0$ the discriminant of $P_1(f)$
is $-u^6$, a nonzero square. Thus Frobenius acts by an even
permutation and $\mu(P_1(f))=1$. For $u=0$ the value is a cube.
Hence $M_{(6)}=q(q-1)$.

\subsection{The method of proof}

In the quadratic case Sawin and Shusterman~\cite[Section 8, (8.5)--(8.6)]{SS}
treat divisors of large degree by fixing the complementary divisor.
For a value of degree $3d$, both divisors can have degree greater
than $d$. We fix only the degrees $K_j$ and vary $f$.
Theorem~\ref{thm:div} gives cancellation as soon as $K>d$,
even if every $K_j\le d$.

Assume \eqref{eq:regular}. Fix a prime $\ell\ne p$ and put
$\Lambda=\overline{\mathbb Q}_\ell$ and $k=\overline{\F}_q$.
For $f\in\M_d$ let $V_j(f)$ be the $\Lambda$-vector space
with basis the distinct roots of $P_j(f)$ in $k$.
Geometric Frobenius $\operatorname{Frob}_q$ permutes this basis
by $x\mapsto x^{1/q}$. For an indeterminate $u$ we have
\begin{equation*}
 \sum_{\substack{C\ {\rm monic}\\ C\mid P_j(f)}}\mu(C)u^{\deg C}
 =\det(1-u\operatorname{Frob}_q\mid V_j(f)).
\end{equation*}
The coefficient of $u^{K_j}$ is $(-1)^{K_j}$ times the trace
on $\bigwedge^{K_j}V_j(f)$. See Sawin~\cite[Lemmas 3.5 and 3.6]{SawinD},
who credits Vlad Matei with the exterior power formula for
$\Lambda_q$, and Lichtman~\cite[proof of Proposition 1]{Lichtman}.
The tensor product of these exterior powers is a summand of
$\bigwedge^K(\bigoplus_j V_j(f))$. We prove vanishing for the
corresponding sheaf. For related uses of tensor products see
Sawin~\cite[Hypothesis 1.3 and Lemmas 5.1--5.2]{SawinANT}
and~\cite[Section 9.2]{Sawin}. We compare the arguments in
Section~\ref{sec:root}.

We use the substitution
\begin{equation*}
 f=T^s\Phi(b)+a,\qquad d=MD+s,\qquad 0\le s<M,\qquad
 b\in\M_D,\qquad \deg a<d-D ,
\end{equation*}
where $a\in\F_q[T]$ and $\Phi\in\F_q[X]$ is monic of degree
$M$ with $p\nmid M$. This parametrizes $\M_d$ exactly once.
We choose $\Phi$ to control the geometric monodromy of the roots
in $X$ of $P(T,T^s\Phi(X)+a)$ over $k(T)$.
For most $a$ each root of $P$ gives $M$ distinct roots.
At suitable branch points inertia acts by a transposition
on one set and has odd order on the others. An odd power
isolates a single transposition, even when branch points
coincide.

Following Sawin and Shusterman~\cite[Lemmas 3.3--3.5]{SS}
and Sawin~\cite[Lemmas 3.9 and 3.10]{Sawin}, we compactify
the space of $b$. At infinity we separate the free simple
points of the divisor from the remaining points.
While the factors at the latter points still vary, we divide
the polynomial defining the direction by their product.
The quotient disappears from the divisibility conditions even
when the factors share roots. Once they are fixed, the free
points determine the remainder through a map to the units
modulo this product.

Where dimension alone does not suffice, $K>d$ forces exterior
degrees greater than $g$ at a positive proportion of the free
points. Each basis vector there uses two roots from one set.
Their transposition changes its sign. We can realize this
transposition using inertia away from the support of the
modulus, so it acts trivially on the character twist. To pass to arbitrary constructible coefficients
we isolate the highest nonzero cohomology sheaf and apply
Fourier inversion over finite extensions.

For fixed $q$ we also need a Betti bound of the form $\exp(O_g(d))$.
An additive twist realizes the sign sheaf in one degree.
The estimates of Wan and Zhang~\cite[Theorem 1.3.10(iii)]{WZ}
and Deligne~\cite[Corollary 3.3.4]{WeilII} then give a power saving.

For $K\le d$ we evaluate the main term by a multivariable
generating function. Fixing successive leading coefficients
of $f$ accounts for the integral $I_d(\mathbf P)$ at infinity.

Section~\ref{sec:change} gives the substitution and
Sections~\ref{sec:twists} and~\ref{sec:root} the vanishing.
Section~\ref{sec:betti} completes the proof of Theorem~\ref{thm:div}.
We evaluate the main term in Section~\ref{sec:main} and prove
Theorems~\ref{thm:main} and~\ref{thm:mixed} in Section~\ref{sec:infty}.

\section{A polynomial substitution}\label{sec:change}

Until the end of Section~\ref{sec:betti} we assume
\eqref{eq:regular}, $q\ge q_0(g)$ and $d$ sufficiently large
in terms of $g$. In particular we take $d\ge64r$. The roots
of $P$ are distinct, but their Galois group need not be transitive.
We work over $k=\overline{\F}_q$ when discussing geometric
points.

We need to find many simple zeros of certain polynomials
obtained by substitution. The following estimate for the
remaining zeros will also be used to remove proper powers.
For the density of squarefree values of a fixed polynomial
over a ring of functions, see Poonen~\cite[Theorem 8.1]{Poo}.
Here we estimate the loss from square divisors of a given
degree uniformly as the coefficients vary.

\begin{lemma}\label{lem:square}
Let $r\ge3$ and let $U(T,Z)\in k[T,Z]$ have degree at most $r$ in $Z$.
Off a finite set $S\subset k$ suppose $U(\alpha,Z)$ has the
same positive degree as $U$ in $Z$ and has simple roots.
For $a\in k[T]$ of degree less than $m$, let $N$ bound
$\deg_T U(T,a)$ for all such $a$. Let $2J\le\min(m,N)$.
The number of $a\in\F_q[T]$ in this range for which
$U(T,a)$ has a monic square divisor $B^2$ with $B\in k[T]$
of degree $J$ supported outside $S$ is at most
\begin{equation*}
 r^{N+1}q^{m-J}.
\end{equation*}
\end{lemma}

\begin{proof}
Consider the equations $U(T,a)=B^2 V$ with $\deg V\le N-2J$.
For fixed $B$ the possible classes of $a$ modulo $B^2$ form
a finite set. For every root of $B$ each choice of a
root of the reduction of $U$ lifts uniquely to the required
power of the linear factor. Thus the dimension is at most
$J+(m-2J)=m-J$, since $V$ is determined. The
$N+1$ coefficient equations have total degrees at most $r$,
as $r\ge3$. B\'ezout's inequality gives $r^{N+1}$ as an upper
bound for the sum of the degrees of the components. Restricting
to the open set of permitted $B$ and taking the closure merely
discards components. The same bound holds for the closure of
the projection to $a$ by the degree inequality for linear
projections, see Krick, Pardo and Sombra~\cite[Section 1.2.1]{KPS}.
By Lachaud and Rolland~\cite[Theorem 2.1]{LR}, a closed
subset over $k$ of dimension at most $v$ and sum of degrees
$E$ contains at most $Eq^v$ points of the ambient rational
grid. Taking $v=m-J$ and $E=r^{N+1}$ proves the assertion.
In particular $B$ need not be defined over $\F_q$.
\end{proof}

\subsection{The cover}

For odd $p$ choose the least even $M\ge2r$ with
$p\nmid M(M-1)$. For $p=2$ take $M=2r+1$. Then
\begin{equation*}
 2r\le M\le3r,\qquad
 \Phi(X)=\begin{cases}
 X^{M-1}(X+1)&(p\ne2),\\
 X^M+X^2&(p=2).
 \end{cases}
\end{equation*}
For $p\ge5$ one of $2r,2r+2$ works. For $p=3$
one of $2r,2r+2,2r+4$ works, and when $r=3$ we can take $8$.
Define
\begin{equation*}
 D=\lfloor d/M\rfloor,\quad s=d-MD,\quad m=d-D .
\end{equation*}
With $D\ge1$, the map
\begin{equation}\label{eq:change}
 (b,a)\longmapsto T^s\Phi(b)+a,\qquad
 b\in\M_D,\quad a\in\F_q[T],\quad \deg a<m
\end{equation}
is a bijection onto $\M_d$. Write
$b=T^D+b_1T^{D-1}+\cdots+b_D$. For $1\le j\le D$ the
coefficient of $T^{d-j}$ in $T^s\Phi(b)$ is $Mb_j$ plus
a polynomial in $b_1,\ldots,b_{j-1}$. Since $p\nmid M$,
these coefficients determine $b$. All lower coefficients
are supplied by $a$.

Let $U$ be an indeterminate. In odd characteristic set
$c=\Phi(-(M-1)/M)$ and in characteristic two set $c=0$.
For independent indeterminates $v,w$ and odd $p$,
Uchida's theorem~\cite[Theorem 1]{Uchida} applied to the
reciprocal polynomial gives the group $S_M$ for
$X^M+vX^{M-1}+w$ over $k(v,w)$. See also Smith~\cite{Smith}.
S.~D.~Cohen~\cite[corrected Corollary 3]{CohenS} treats both
this case and $X^M+vX^2+w$ for $p=2$.
In characteristic two M\"uller~\cite{Mueller} treats
$X^M+X^2-U$ itself by considering inertia at zero.
We record the finite inertia groups for the two covers.

\begin{lemma}\label{lem:cover}
The splitting field of $\Phi(X)-U$ over $k(U)$ has group $S_M$.
Inertia at $c$ acts by a transposition and has order two.
All other finite inertia groups have orders dividing an
odd integer $a_0$, where $a_0=M-1$ for odd $p$ and $a_0=1$
for $p=2$.
\end{lemma}

\begin{proof}
The degree $M$ map is separable and the group is transitive.
In odd characteristic the derivative is
$X^{M-2}(MX+M-1)$. The nonzero critical point is simple and
has nonzero image $c$. The fiber at zero has one simple point
and one point of index $M-1$. Both finite branch values
are tame, so their inertia generators are a transposition
and an $(M-1)$-cycle. The cycle makes the stabilizer of its
fixed letter transitive on the others. Double transitivity
and the transposition give $S_M$.

In characteristic two the derivative is $X^{M-1}$. The only
finite branch fiber is $X^2(X^{M-2}+1)$, with a double point
and $M-2$ simple points. Over $k((U))$ the simple factors
split. A root reducing to zero has valuation $1/2$ since
$U=X^2(1+X^{M-2})$. Thus the remaining factor gives a
separable quadratic extension and inertia acts by a single
transposition. At infinity put $t=1/X$. Then
$U^{-1}=t^M/(1+t^{M-2})$. Since $M$ is odd, the unit
$1+t^{M-2}$ has an $M$th root in $k[[t]]$.
Thus $U^{-1}$ is the $M$th power of a uniformizer.
As $k$ contains the $M$th roots of unity, the completed
extension is already cyclic of degree $M$, so the Galois
closure is tamely ramified at infinity. Quotienting by the
normal subgroup generated by the finite inertia groups leaves a connected
cover tame at infinity and unramified elsewhere. Its degree
is one by Riemann--Hurwitz. The original group is therefore transitive
and generated by transpositions, which gives $S_M$ by the
connectedness of their graph. This is also the characteristic
two case of the criterion of Geyer~\cite[Appendix, Proposition 4.2]{Geyer}.
\end{proof}

\subsection{Pulling back the cover}

Set
\begin{equation*}
 Q_j(T,X)=P_j(T,T^s\Phi(X)+a),\quad Q=\prod_j Q_j,\quad
 L_j=g_j M,\quad L=gM .
\end{equation*}
Let $\theta_1,\ldots,\theta_g$ be the distinct roots of $P$
in its splitting field $F$ over $k(T)$. The roots of $Q$
are grouped according to the equations
$\Phi(X)=(\theta_i-a)/T^s$. The following allowance for deleting
points will be needed in Section~\ref{sec:root}. In particular
the points may be chosen after $a$ has been fixed.

For constant roots Pollack~\cite[Lemmas 7 and 8]{Pollack}
chooses auxiliary polynomials with disjoint finite branch loci
to obtain a direct product. Entin~\cite[Section 6, proof of
Theorem 2.5]{Entin} constructs inertia elements acting as
transpositions on individual sets of roots. He credits Zannier
with the idea of Proposition~6.1 in that argument. Here the
$\theta_i$ vary on a curve. We first show that each symmetric
group survives the pullback, then separate its transpositions
from the other inertia actions.

\begin{proposition}\label{prop:inertia}
For $d$ sufficiently large in terms of $g$, all but
$O_g(q^{m-d/(64r)})$ choices of $a$ in \eqref{eq:change}
give a polynomial $Q$ separable in $X$ with the following
property. After omitting any set of at most $d/100$
finite points of the $T$ line, the normal subgroup of
$\operatorname{Gal}(Q/k(T))$ generated by inertia at the
remaining finite points contains $(S_M)^g$, acting separately
on the $g$ sets of roots.
\end{proposition}

\begin{proof}
We first count simple points over $c$ after pulling back
$\Phi(X)=U$ by each of the $g$ functions $(\theta_i-a)/T^s$.
Two bounds will be needed. A proportion greater than $1-2/M$
will ensure that the group on each set remains $S_M$.
One simple point outside the omitted fibers will then
suffice to isolate a transposition.

Let $C$ be the smooth projective curve with function field $F$,
and let $\pi:C\to\PP^1_k$ be given by $T$, of degree $b_0\le g!$.
Let $S$ consist of $0,\infty$ and the zeros of the leading
coefficient and discriminant of $P$ in $Z$. Off $S$ the roots
are integral and distinct in the residue field, and the cover
is unramified by simple root lifting. The resultant formula
gives
\begin{equation*}
 |S|\le 2+(1+2g)n\le4r^2d
\end{equation*}
for large $d$. Denote the ramification index at $x$ by $e_x$.

Take $J=\lfloor d/(32r)\rfloor$. At every $x$ above infinity
and for every $i$ discard those $a$ for which
$\ord_x(\theta_i-a)>-e_x(m-J)$. Two such polynomials differ
by one of degree less than $m-J$. This discards at most
$gb_0q^{m-J}$ choices. For the remaining $a$ the map
\begin{equation*}
 u_i=(\theta_i-a)/T^s,\qquad M_i=\deg u_i
\end{equation*}
has a pole at every point over infinity, with
$M_i\ge b_0(m-J-s)>b_0d/2$ for large $d$.

We bound the multiplicity lost in the fiber $u_i=c$.
At points $x$ over finite members of $S$ put
$l_x=\max(0,\ord_x(u_i-c))$, and for finite $\alpha\in S$ put
$r_\alpha=\max_{x\mid\alpha}\lceil l_x/e_x\rceil$.
If $\sum l_x\ge b_0J$, then $\sum r_\alpha\ge J$, since
$\sum_{x\mid\alpha}e_x=b_0$.
Choose integers $0\le k_\alpha\le r_\alpha$ of sum $J$.
For each positive $k_\alpha$ select one $x$ over $\alpha$
with $l_x\ge (k_\alpha-1)e_x+1$. This inequality fixes $a$
modulo $(T-\alpha)^{k_\alpha}$ whenever soluble, since two
solutions differ by an element of order at least
$(k_\alpha-1)e_x+1+s\ord_x T$ at $x$.
For each $i$ the number of discarded choices is thus at most
\begin{equation*}
 \binom{|S|+J}{J} b_0^J q^{m-J}.
\end{equation*}
The $J$ independent conditions by interpolation over
$k$ leave at most $q^{m-J}$ rational choices, as can also
be seen by choosing $J$ pivot columns.

The polynomial $P(T,a+T^s c)$ is nonzero by the poles just
found. If its multiple zeros outside $S$ have total multiplicity
at least $3J$, it has a square divisor as in
Lemma~\ref{lem:square} since $\lfloor l/2\rfloor\ge l/3$
for $l\ge2$. Apply that lemma to $P(T,Z+T^s c)$ with $N=n$.
Here $2J\le\min(m,n)$ and the weight bound on $P$ gives
$\deg_T P(T,a+T^sc)\le n$. The additional cost is at most $r^{n+1}q^{m-J}$. Both
$r^{n+1}$ and the combinatorial factor above are at most
$2^{6r^2d}$, since $\binom{|S|+J}{J}\le 2^{|S|+J}$,
$\log_2(g!)\le r^2$ and $n\le (r+1)d$. As
$J\ge d/(48r)$ for $d\ge64r$ and $\log_2q\ge6000r^5$, we have
\begin{equation*}
 J-\frac{6r^2d}{\log_2 q}
 \ge \frac{d}{48r}-\frac{d}{1000r^3}>\frac{d}{64r}.
\end{equation*}
This gives the asserted bound for the number of excluded $a$.

Outside $\pi^{-1}(S)$ the order of a zero of $u_i-c$ is the
order of $P(T,a+T^sc)$ at the corresponding base point.
Only one root can contribute and $\pi$ is unramified
there. Each multiple zero on the base accounts for at most
$b_0$ times its multiplicity on $C$. Together with the bound
$b_0J$ over $S$ this leaves at least $M_i-4b_0J$ simple
points of the fiber over $c$ outside $\pi^{-1}(S)$. In
particular $u_i$ is separable and
\begin{equation}\label{eq:simple}
 M_i-4b_0J>M_i(1-2/M),\qquad M_i-4b_0J-b_0d/100>0 ,
\end{equation}
since $4J<d/M$.

Let $E$ be the splitting field in Lemma~\ref{lem:cover} and
embed $k(U)$ in $F$ via $U\mapsto u_i$. The image $H$ of
$\operatorname{Gal}(EF/F)$ in $S_M$ has fixed field
$E\cap F$. If $H$ is proper, the transpositions in $H$
give a disconnected graph and their number is at most
$\binom{M-1}{2}$. If $\mathcal T$ is the conjugacy class of
transpositions, the proportion of cosets in $S_M/H$ fixed
by a given transposition is therefore
\begin{equation*}
 \frac{|H\cap\mathcal T|}{|\mathcal T|}
 \le \binom{M-1}{2}\bigg/\binom M2=1-\frac2M .
\end{equation*}
The map $u_i$ factors through the curve of $E^H$.
The points of this curve over $c$ correspond to inertia
orbits on these cosets, with ramification indices their
lengths. The decomposition group equals inertia $I$
since the residue field is algebraically closed. For the coset
$\sigma H$ the tower formula gives the index
$[I:I\cap\sigma H\sigma^{-1}]$, also for wild inertia. Each simple point of $u_i$
over $c$ must map to a fixed coset. Since the map from $C$ to
the curve of $E^H$ has degree $M_i/[S_M:H]$, there would
be at most $M_i(1-2/M)$ simple points, contrary to
\eqref{eq:simple}. Thus the group on the $i$th set over $F$
is $S_M$.

The splitting field of $Q$ contains $F$, since evaluating
$T^s\Phi(X)+a$ on the roots recovers all the $\theta_i$.
Each of the $g$ equations is separable since $u_i$ is
nonconstant, and the sets of roots are disjoint.
After the permitted deletions choose for each $i$ a surviving
simple point $x$ as in \eqref{eq:simple}. The map
$k[[U-c]]\to\widehat{\mathcal O}_{C,x}$ is an isomorphism
because $u_i-c$ is a uniformizer. Let $F_i$ be the splitting
field over $F$ of $\Phi(X)-u_i$ and let $F'$ be the compositum
of all the $F_i$. Choose a place $y$ of $F'$ above $x$ and
write $y_i$ for its restriction to $F_i$. In the tower of
completed fields the restriction map on inertia groups
\begin{equation*}
 I_y(F'/F)\longrightarrow I_{y_i}(F_i/F)
\end{equation*}
is onto, since the residue fields are algebraically closed
and the extensions are Galois. We may therefore lift the
transposition on the $i$th set to an element of $I_y(F'/F)$.
No other $u_{i'}$ takes the value
$c$ or $\infty$ at $x$. It may take another branch value.
Its inertia image is a subgroup of the corresponding inertia
group before pullback and thus has order dividing $a_0$.
Raising the chosen element to the odd power $a_0$ leaves
exactly the one transposition. This element belongs to
inertia over the $T$ line as well. Conjugating by the group
over $F$, which projects onto $S_M$ on each set, gives all
transpositions supported on that set. This proves the proposition.
\end{proof}

\section{Detecting cohomology by characters}\label{sec:twists}

We work over $k=\overline{\F}_q$ with coefficients in
$\Lambda=\overline{\mathbb Q}_\ell$, where $\ell\ne p$ is prime.
We write $\hc^i$ for \'etale cohomology with compact supports
and $\cH^i$ for the ordinary cohomology sheaves of a complex.
The boundary calculation in Section~\ref{sec:root} will give a
constructible sheaf on a group of units. We show how to treat an
arbitrary such sheaf once we have estimates for characters.

For $e\ge1$ write $R_e=k[t]/(t^e)$.
We regard $R_e^\times$ and $U_e=1+tR_e$ as algebraic groups with
their natural split models over $\mathbb F_q$.
Let $\cJ$ be a finite product of such groups.
For a finite extension $E/\mathbb F_q$ and a character
$\chi$ of $\cJ(E)$ with values in $\Lambda^\times$, write
$\mathcal L_\chi$ for the rank one lisse sheaf on $\cJ$ obtained
from the Lang covering $g\mapsto \operatorname{Fr}_E(g)g^{-1}$,
where $\operatorname{Fr}_E$ raises coordinates to the power $\#E$.
We choose the convention for which geometric Frobenius
$\operatorname{Frob}_{E,x}$ at $x\in\cJ(E)$ has trace $\chi(x)$
on the stalk. The group law on the covering gives
multiplicativity of $\cL_\chi$. For this construction and
compatibility with norms see Deligne~\cite[Sections 1.4 and 1.5]{DelS}
and Forey, Fres\'an and Kowalski~\cite[Section 1.6]{FFK}.

Forey, Fres\'an and Kowalski~\cite[Proposition 1.20]{FFK}
show that the Fourier transforms of the trace functions over
all finite extensions determine the class of a complex in
the Grothendieck group. We need an upper bound for the
degrees of its ordinary cohomology sheaves. We first isolate
the highest such sheaf on a curve and then apply Fourier
inversion to that sheaf.

\begin{lemma}\label{lem:detect}
Let $E_0$ be a finite extension of $\F_q$ over which
$\cK\in D^b_c(\cJ,\Lambda)$ is defined. Suppose that for some
integer $N$ we have
\begin{equation*}
 \hc^i(\cJ,\cK\otimes\cL_\chi)=0\qquad(i>N)
\end{equation*}
for every finite extension $E/E_0$ and every character $\chi$
of $\cJ(E)$. Then $\cH^i(\cK)=0$ for $i>N$.
\end{lemma}

\begin{proof}
Suppose first that $\cJ$ is $\mathbb G_a$ or $\mathbb G_m$. If the
assertion fails, take $b>N$ maximal with
$\cH^b(\cK)\ne0$ and put $A=\cH^b(\cK)$. In the spectral sequence
\begin{equation*}
 E_2^{u,v}=\hc^u(\cJ,\cH^v(\cK)\otimes M)\Longrightarrow
 \hc^{u+v}(\cJ,\cK\otimes M),\qquad M=\cL_\chi ,
\end{equation*}
only columns $0,1,2$ occur. Since the differential on page $s$
has bidegree $(s,1-s)$, the terms $(1,b)$ and $(2,b)$
survive to the limit. Thus $\hc^1(\cJ,A\otimes M)=\hc^2(\cJ,A\otimes M)=0$
for every $M$.

The only remaining differential from the top row goes from
$(0,b)$ to $(2,b-1)$.
On a dense open curve where $\cH^{b-1}(\cK)$ is lisse, duality
shows that a nonzero target requires $M^\vee$ to be a quotient
of that sheaf. Removing finitely many points does not change
$\hc^2$. The rank one quotients occur among the finitely many
Jordan--H\"older factors of the geometric representation on
this open set. For a related choice of twist see Sawin and
Shusterman~\cite[proof of Lemma 3.10, (3.64)]{SS}.
For each $E$, the $|\cJ(E)|$ characters
give geometrically distinct lines even on this open curve,
since the inverse image of this open set in the Lang torsor
is a nonempty open subset of the connected smooth group $\cJ$. Take $E$ large
and one twist avoiding those quotients. Then $(0,b)$ survives,
so $\hc^0(\cJ,A\otimes M)=0$ for this choice.

It follows that $A$ has no nonzero subsheaf of finite support,
since such a subsheaf would give a compactly supported section
after every twist. Conversely, a nonzero compactly supported
section for any twist would give a map $M^\vee\to A$ with
nonzero image of finite support, as every proper closed subset
of either affine curve is finite. Hence
$R\Gamma_c(\cJ,A\otimes M)=0$ for \emph{every} Lang twist.

Fix $x_0\in\cJ(k)$ and a finite extension $E/E_0$ over which
$x_0$ is defined. The trace formula for each
character gives
\begin{equation*}
 \sum_{x\in \cJ(E)}\chi(x)\Tr(\operatorname{Frob}_{E,x}\mid A_{\bar x})=0 .
\end{equation*}
Orthogonality of characters gives zero trace at each $x$.
Applying this at $x_0$ over every finite extension of $E$
gives zero trace for all positive powers of Frobenius. Newton's identities
give $\det(1-u\operatorname{Frob}_{E,x_0}\mid A_{\bar x_0})=1$.
Since Frobenius is invertible, the stalk is zero. This holds
at every closed point and contradicts $A\ne0$.

We conclude by induction on $\dim \cJ$, the assertion for a point
being immediate. Use $R_e^\times=\mathbb G_m\times U_e$.
If some $e\ge2$, take $H=1+t^{e-1}R_e\simeq\mathbb G_a$
in that principal unit factor. Otherwise take one torus factor
$H=\mathbb G_m$. The quotient $\pi$ from $\cJ$ to $Y=\cJ/H$
has a section over $\mathbb F_q$ as a map of varieties, obtained
by setting the last coefficient to zero or the omitted coordinate to one.

Every character of $H(E)$ extends to a character $\chi$ of
$\cJ(E)$, since $\Lambda^\times$ is divisible.
By functoriality of the Lang covering, the restriction of
$\mathcal L_\chi$ to $H$ realizes the given character.
On enlarging $E$ the same geometric sheaf is obtained by composing
the character with the norm, by the factorization of the Lang map
through the norm. For $[E':E]=h$ the identities are
\begin{equation*}
 \Norm_{E'/E}(x)=\prod_{i=0}^{h-1}\operatorname{Fr}_E^i(x),\qquad
 \frac{\operatorname{Fr}_E(\Norm_{E'/E}(x))}{\Norm_{E'/E}(x)}
       =\frac{\operatorname{Fr}_{E'}(x)}{x}.
\end{equation*}
Thus, after passage to a common finite extension, the product
of $\mathcal L_\chi$ and the pullback of any Lang twist on
$Y$ is again a permitted twist.
By the projection formula and induction,
$R\pi_!(\cK\otimes\mathcal L_\chi)$ has no cohomology sheaves above
$N$. This complex still descends to a finite field.

For $y\in Y(k)$ choose a finite extension $E_y/E_0$ containing
a field of definition of $y$ and of its lift. Translation by
this lift identifies $H$ with $\pi^{-1}(y)$ over $E_y$.
For each finite extension $E/E_y$ every character of $H(E)$
extends as above. Multiplicativity identifies
its translated twist up to a constant line. Compactly supported
base change at $y$ gives the vanishing above $N$ for all these
twists on the fiber. Applying the one-dimensional assertion
over $E_y$ gives the desired vanishing at every closed point
of the fiber.
This proves the lemma by constructibility.
\end{proof}

The use of extension fields is essential even for
$\mathbb G_m$. Take a Kummer sheaf of order $m$ with
$(m,p)=1$ and $m\nmid q-1$, and sum its conjugates over a
Frobenius orbit. The sum descends to $\F_q$, but after any
twist from $\F_q^\times$ all the summands remain nontrivial
Kummer sheaves. Their compactly supported cohomology vanishes,
as follows by decomposing the direct image under a power map.

\subsection{A consequence for configurations}

Let $V$ be a smooth connected curve over $k$ and let
$\operatorname{Conf}_R(V)$ denote the open set of ordered
pairwise distinct points in $V^R$. The next estimate allows
a twist pulled back by the product of maps from the individual
coordinates.

\begin{lemma}\label{lem:config}
For $1\le\nu\le R$ let $L_\nu$ be a lisse sheaf on $V$ and
let $\lambda_\nu:V\to \cJ$ be a morphism. Fix a common finite
field of definition $E_0$ for the curve, the sheaves and the maps. Write
\begin{equation*}
 S=\operatorname{Conf}_R(V),\qquad
 \lambda(x)=\prod_{\nu=1}^R\lambda_\nu(x_\nu),\qquad
 L=\left.\Big(\boxtimes_{\nu=1}^R L_\nu\Big)\right|_S .
\end{equation*}
Fix an integer $0\le z\le R$. Suppose that for at least $z$
indices $\nu$ we have
\begin{equation*}
 \hc^2(V,L_\nu\otimes\lambda_\nu^*\cL_\chi)=0
\end{equation*}
for every Lang twist on $\cJ$ over every finite extension of
$E_0$ as in Lemma~\ref{lem:detect}.
Then for any constructible sheaf $F$ on $\cJ$,
\begin{equation*}
 \hc^v(S,L\otimes\lambda^*F)=0
       \qquad (v>2R-z/2+2\dim \cJ).
\end{equation*}
\end{lemma}

\begin{proof}
For the spectral sequence associated with a stratification,
including the diagonal stratification of a power of a curve,
see Petersen~\cite[Theorem 3.3]{Pet}. Here we remove one
diagonal at a time to keep track of the marked indices.
Mark $z$ of the indices in the hypothesis and fix a Lang twist
$M$. By multiplicativity the sheaf $L\otimes\lambda^*M$ is
the restriction of $\boxtimes_\nu(L_\nu\otimes\lambda_\nu^*M)$.
For a graph $\Gamma$ on the indices, impose $x_i\ne x_j$
for every edge $ij$. We want the complete graph. Deleting
an edge $e$ removes one condition. The closed complement
of the original open set in this larger one is described
by contracting $e$ and replacing the two sheaves by their
tensor product. Parallel edges impose a single condition,
and a loop gives the empty set. Thus if $b(\Gamma)$ denotes
the largest degree with nonzero compactly supported cohomology,
with value $-\infty$ if there is none, localization gives
\begin{equation*}
 b(\Gamma)\le \max\{b(\Gamma-e),\,1+b(\Gamma/e)\}.
\end{equation*}

Iterate until no edges remain. On a product of $R-c$ curves
reached after $c$ contractions,
at least $\max(0,z-2c)$ marked coordinates have never been
identified. By K\"unneth the upper bound, including the shifts, is
\begin{equation*}
 c+2(R-c)-\max(0,z-2c)\le 2R-\lceil z/2\rceil .
\end{equation*}
Thus $\hc^v(S,L\otimes\lambda^*M)$ vanishes above this last bound.

Apply Lemma~\ref{lem:detect} to $R\lambda_!L$, with
$N=\lfloor2R-z/2\rfloor$. The projection formula and the claim
give its hypothesis, and descent follows from the assumed
descent of the data. Tensoring with the sheaf $F$ preserves
the resulting upper bound on the cohomology sheaves.
The assertion follows by the projection formula again and
the cohomological dimension bound $2\dim \cJ$ for compact
supports.
\end{proof}

\section{The root sheaves at infinity}\label{sec:root}

Fix a choice of $a$ satisfying Proposition~\ref{prop:inertia}.
Write $Q_j=\sum_{v=0}^{L_j}Q_{j,v}(T)X^v$, $A_j=Q_{j,L_j}$ and
\begin{equation*}
 e_j=n_j-L_jD,\qquad e=\sum_j e_j=\Delta+gs,\qquad
 h_\circ=\lfloor D/(80r^3)\rfloor .
\end{equation*}
Giving $X$ weight $D$ and $T$ weight one shows that
$\deg Q_{j,v}\le n_j-vD$. For all monic $b$ of degree $D$,
$Q_j(T,b)$ has degree $n_j$ and leading coefficient $b_j^*$
by \eqref{eq:regular}. We will use
\begin{equation}\label{eq:budget}
 L\le 3r^2,\qquad e\le \frac{D}{32r}\quad(d\text{ sufficiently large}),
\end{equation}
since $s<M\le3r$ and $3/100<1/32$.

Let $W\subset\A^1_k$ be the open set where the leading
coefficient and discriminant of $Q$ in $X$ are nonzero.
Write $\cE$ for the direct image of the constant sheaf
$\Lambda$ from $Q(T,X)=0$ over $W$, a lisse sheaf of rank $L$.
The next sheaves are on a different space. Their roots are
taken in $T$ after substituting $X=b(T)$.
On the space $\A^D$ of monic $b$ of degree $D$, let
$\mathcal V_j$ be the direct image of $\Lambda$ under the
finite projection from $Q_j(T,b(T))=0$. Put
\begin{equation*}
 \mathcal V=\bigoplus_j\mathcal V_j,\qquad
 \cH_K=\bigwedge^K\mathcal V,\qquad
 \cH_{\bK}=\bigotimes_j\bigwedge^{K_j}\mathcal V_j.
\end{equation*}
The last sheaf is a direct summand of $\cH_K$. These sheaves
on the space of $b$ are defined over $\F_q$ and mixed of
weights at most zero by finite direct image, tensor products
and passage to summands~\cite{WeilII}. At $b\in\M_D$, proper
base change gives a basis of the stalk of $\mathcal V_j$
indexed by the distinct geometric roots of $Q_j(T,b)$.
Thus, for geometric Frobenius,
\begin{equation}\label{eq:trace}
 (-1)^K\Tr(\operatorname{Frob}_b\mid(\cH_{\bK})_{\bar b})
  =\prod_j\left(\sum_{\substack{C_j\in\M_{K_j}\\
                         C_j\mid Q_j(T,b)}}\mu(C_j)\right).
\end{equation}
The determinant polynomial for each $j$ is the product
of $1-u^{\deg\pi}$ over its distinct prime divisors.
A root common to two components occurs once in each sheaf.

Rodgers~\cite[Propositions 9.1 and 9.3]{Rodgers} gives the
sign and hook character expansions for $\mu$ and $\Lambda_q$,
the latter up to a term supported on polynomials with a
repeated prime factor. For the treatment of ramification see
Gadish~\cite[Definition 1.1 and Section 1.3]{Gadish} and
Sawin~\cite[Remark 3.3]{SawinD}. For the relation with the
functions of von Mangoldt type of Hast and Matei~\cite[Definition 4.3]{HM}
see Sawin~\cite[Remark 3.4]{SawinD}. Lichtman~\cite[proof of
Proposition 1]{Lichtman} uses the exterior power formula
for prime pairs. In \eqref{eq:trace}, taking distinct roots
makes the identity valid also at a multiple root.

Sawin~\cite[Section 9.2]{Sawin} combines his Lemmas~8.13
and~9.8(1) to express Dirichlet
convolutions of von Mangoldt functions with prescribed factor
degrees by inducing tensor products of exterior powers of
standard representations from products of symmetric groups.
See (9.5) in the proof of his Lemma~9.9.
There the factors have a prescribed product,
which varies in an arithmetic progression to a squarefree modulus.
In \eqref{eq:trace} the divisors belong to the separate values
$P_j(f)$ at the same argument $f=T^s\Phi(b)+a$.

The sum of the exterior degrees also occurs in the work of
Sawin~\cite[Hypothesis 1.3 and Lemmas 5.1--5.2]{SawinANT}
on moments of $L$-functions. Write $N$ for his parameter $n$
and $\mathcal L$ for the universal sheaf of rank $N-1$ on his
space of primitive characters. His hypothesis concerns vanishing
in high degrees for certain irreducible summands of determinant
twists of tensor products of exterior powers of $\mathcal L$.
It excludes the geometric summands already present in
$\mathcal L^{\otimes u}\otimes(\mathcal L^\vee)^{\otimes v}$
with $u,v<N$. In the absence of a determinant twist, his
Lemma~5.2 takes $A$ to be the sum of the exterior degrees.
For $A<N$ all the summands are excluded. For $A\ge N$ the
proof of his Lemma~5.1 shows that the symmetric group on $A$
letters acts through the sign character on the compactly
supported cohomology of $\mathcal L^{\otimes A}$ in degrees
greater than $N+\lfloor A/p\rfloor-\lfloor N/p\rfloor+1$.
These groups vanish since the alternating part of the tensor
power is $\bigwedge^A\mathcal L=0$.

Here $K>d$ need not imply $\cH_K=0$. The number $d$ is the
dimension of the original space of arguments, whereas the
stalk of $\mathcal V$ can have dimension as large as $n$.
We use the inequality on the boundary of the space of $b$.
It forces large exterior degrees at many distinct points,
where inertia supplies the transpositions needed to exclude
invariants, even after a character twist.

The following vanishing gives the required bound on the
degrees occurring in the trace formula.

\begin{proposition}\label{prop:vanish}
For $d<K\le n$ and all sufficiently large $d$ in terms of $g$,
we have
\begin{equation*}
 \hc^v(\A^D_k,\cH_K)=0\qquad(v>2D-h_\circ+1).
\end{equation*}
\end{proposition}

\subsection{The boundary and its strata}

Sawin and Shusterman~\cite[Lemmas 3.3--3.5 and Corollary 3.7]{SS}
bound the support of a direct image on a distinguished
hyperplane. We use such a bound for the higher direct images
of large index. For small indices we describe the restriction
on each stratum. Compare the local pullback in
Sawin~\cite[Lemma 3.9]{Sawin}, the unipotence in his Lemma~3.10
and the localization argument in his Lemma~4.1.

Let $j:\A^D_k\hookrightarrow\PP^D_k$ be the standard inclusion
and let $\iota$ denote the inclusion of its complement $\partial$.
Use homogeneous coordinates $[\tau:h_0]$ with $h_0(T,U)$ a binary
form of degree $D-1$. Put
\begin{equation*}
 h(T,U)=\tau T^D+U h_0(T,U),\qquad b(T)=h(T,1)/\tau\quad(\tau\ne0).
\end{equation*}
For $v>D+1$ localization and Artin vanishing give
\begin{equation}\label{eq:boundary}
 \hc^v(\A^D_k,\cH_K)\simeq H^{v-1}(\partial,\iota^*Rj_*\cH_K).
\end{equation}
To see this, insert $j_!\cH_K$ and $Rj_*\cH_K$ in the localization
triangle on $\PP^D_k$ and use $H^w(\A^D_k,\cH_K)=0$ for $w>D$
by Beilinson, Bernstein and Deligne~\cite[Corollary 4.1.4]{BBD}.
We shall also use
\begin{equation}\label{eq:perverse}
 \dim\operatorname{supp} R^ij_*\cH_K\le D-i .
\end{equation}
In the middle perverse $t$-structure the sheaf $\cH_K[D]$
belongs to $\,{}^pD^{\le0}$ by the support condition. As $j$ is
an affine open immersion, $Rj_*$ preserves this upper bound
\cite[(4.0.1$'$) and Theorem 4.1.1]{BBD}.
Applying the support condition again gives \eqref{eq:perverse}.
No smoothness of the incidence variety is required here.

At a point of $\partial$ the form $h=Uh_0$ gives a divisor of
degree $D$ on $\PP^1$, containing infinity. We call its simple
points in $W$ free. The other points, counted with multiplicity,
form the bad part, of degree $B\ge1$. From now on $R=D-B$
denotes the number of free points. Stratify by the multiplicities outside $W$
and the multiplicity partition in $W$. The positions of the
bad points in $W$ vary in dimension at most $B/2$, since they
have multiplicity at least two. Each stratum has dimension at
most $R+B/2$.

We give the strata and the spaces of labelled points their
reduced structures.
For upper bounds on compactly supported cohomology we may label
the distinct points in $W$ of any given multiplicity. In fact
the map taking labelled positions to the divisor is finite over
the stratum. To see this, first allow all collisions and use
the proper map from a product of projective lines, which has
finite fibers. Its inverse image of the stratum has precisely
the required distinct positions in $W$, since a collision or a
specialization to a fixed point reduces their number. This also
gives a finite stratification by locally closed sets, whose
frontiers are unions of strata. For the labelled map the group
permuting labels of equal multiplicity is transitive on every
geometric fiber. Proper base change and averaging in characteristic
zero recover any sheaf on the stratum as the invariant summand
of the direct image of its pullback. This argument permits
inseparable maps when a multiplicity is divisible by $p$.

On a labelled stratum project to the positions of the moving
bad points. For any fixed such positions the fiber is the
ordered configuration space of $R$ points in $W'$, where
$W'$ is $W$ with those positions removed. We describe the
restriction of the boundary complex to this fiber.

\subsection{Restriction to a boundary stratum}

Keep the bad part fixed. The fiber just described is
$S=\operatorname{Conf}_R(W')$. Write $x_\nu$ for the projections.
Choose a form $H_0$ of degree $B-1$ such that $UH_0$ cuts out
the bad part. The map $u:S\to\PP^D$ is given by
\begin{equation*}
 \tau=0,\qquad h_0=H_0\prod_{\nu=1}^R(T-x_\nu U).
\end{equation*}
Let $\overline Q_{j,v}$ be the homogenization of $Q_{j,v}$
to degree $n_j-vD$ and $\overline A_j=\overline Q_{j,L_j}$.
The divisors which will occur in the proof are
\begin{equation*}
 Z_j=\operatorname{div}\big(\overline A_j(UH_0)^{L_j}\big),
 \qquad Z_*=\sum_j Z_j,\qquad
 \delta_j=\deg Z_j=L_jB+e_j,\qquad \delta=LB+e .
\end{equation*}
Thus $\deg Z_*=\delta$. In particular we count the zeros of
$\overline A_j$ at infinity when $\deg A_j<e_j$.

Choose $\alpha\in k$ outside the finite support of $Z_*$.
On $\PP^1\setminus\{(\alpha:1)\}$ use the coordinate
$z=U/(T-\alpha U)$, so we may put $(T,U)=(1+\alpha z,z)$.
In this chart infinity is $z=0$. Write $G_j^0$ for the monic
polynomial cutting out $Z_j$, and $G^0=\prod_jG_j^0$. Put
\begin{equation*}
 \cJ=(k[z]/G^0)^\times,\qquad
 \lambda_0(x)=1+(\alpha-x)z\bmod G^0,\qquad
 \lambda=\prod_{\nu=1}^R\lambda_0(x_\nu).
\end{equation*}
Here $\cJ$ is an algebraic group of dimension $\delta$ and
$\lambda:S\to \cJ$ is a morphism. In fact $\lambda_0$ is
defined on the whole affine line away from the finite points
of $Z_*$. At $x=\alpha$ its value is one.

In Sawin's calculation for squarefree
progressions~\cite[Lemma 3.9]{Sawin}, smooth base
change gives a pullback description on each stratum.
Here we must allow common factors among the $G_j^0$ and
retain the exterior powers at the free points.
The free points enter the boundary sheaf in two ways. Each
gives a copy of the root sheaf on $W$, and their product
modulo $G^0$ determines the remaining factor.

\begin{lemma}\label{lem:jets}
Suppose $\delta<D$. For every $i\ge0$ the sheaf
$u^*R^ij_*\cH_K$ on $S$ is a finite direct sum of sheaves
of the form
\begin{equation*}
 \left(\bigotimes_{\nu=1}^R x_\nu^*
       \big({\textstyle\bigwedge^{a_\nu}}\cE\big)\right)
       \otimes\lambda^*\cF,\qquad
 0\le a_\nu\le L,\qquad 0\le K-\sum_\nu a_\nu\le\delta,
\end{equation*}
where $\cF$ is a constructible sheaf on $\cJ$.
\end{lemma}

\begin{proof}
We work on the punctured affine cone of pairs $(\tau,h_0)$
over $\PP^D$. The formula for $u$ gives a lift of $S$ to this
cone. We use $\kappa\in\{1,\ldots,t\}$ to index the polynomials
$P_\kappa$, reserving $j$ for the open immersion. The root
equation for $Q_\kappa$ is
\begin{equation}\label{eq:root}
 F_{\kappa}(T,U)=\sum_{v=0}^{L_{\kappa}}\tau^{L_{\kappa}-v}
       \overline Q_{\kappa,v}(T,U)h(T,U)^v=0 .
\end{equation}
At $(1,0)$ we have $F_{\kappa}(1,0)=\tau^{L_{\kappa}}b_{\kappa}^*$.
When $\tau=0$ we have $F_{\kappa}=\overline A_{\kappa}(Uh_0)^{L_{\kappa}}$.
Thus the form is nonzero on every fiber. Its zero scheme
is finite and flat of degree $n_{\kappa}$ over the cone, by properness
and the relative Cartier divisor sequence.

\smallskip
\noindent\emph{Separating the factors.}
For each $\kappa$ adjoin a monic polynomial $G_{\kappa}$ of degree
$\delta_{\kappa}$ subject to
\begin{equation}\label{eq:badfactor}
 G_{\kappa}\mid F_{\kappa}(1+\alpha z,z).
\end{equation}
On $S$ take $G_{\kappa}=G_{\kappa}^0$. The quotient there is a nonzero
constant times $\prod_\nu(1+(\alpha-x_\nu)z)^{L_{\kappa}}$ and is
prime to $G_{\kappa}^0$. To check that the projection to the cone
is \'etale along this lift, use the coefficients of the
remainder as equations. At a factorization
$F_\kappa(1+\alpha z,z)=G_\kappa H_\kappa$, the differential
of the remainder with the cone coordinates fixed is
\begin{equation*}
 \dot G_\kappa\longmapsto -H_\kappa\dot G_\kappa\bmod G_\kappa .
\end{equation*}
It is invertible for each $\kappa$, and the Jacobian in the
coefficients of all the $G_\kappa$ is block diagonal.
Only the coprimality of each $G_\kappa$ with its own quotient
is used. Different $G_\kappa$ may share roots.

Homogenizing $G_{\kappa}$ to degree $\delta_{\kappa}$ in the coordinates
$T-\alpha U,U$ gives a divisor of \eqref{eq:root}.
The quotient is taken as a form of degree $n_{\kappa}-\delta_{\kappa}$,
so it retains a possible zero at $(\alpha:1)$.
On the lift its divisor consists of the $x_\nu$, each with
multiplicity $L_{\kappa}$. Consequently on an open neighborhood $E$
of the lift the two divisors on each component are disjoint
and the second is supported in $W$. The failure of either
condition has closed image by properness. We take $E$
small enough that the projection to the cone is \'etale.
Write $w:E\to\PP^D$ for the resulting smooth map and
$\sigma:S\to E$ for the lift.

\smallskip
\noindent\emph{The factors over the free points.}
On the second divisor write $(T,U)=(x,1)$ and adjoin $Y$
satisfying
\begin{equation*}
 Q_{\kappa}(x,Y)=0,\qquad h(x,1)=\tau Y .
\end{equation*}
The resulting scheme is finite over $E$ since $A_{\kappa}$ is
invertible on $W$. Over $\tau\ne0$ the projection is an isomorphism
with inverse given by $Y=h(x,1)/\tau$, since
$F_{\kappa}(x,1)=\tau^{L_{\kappa}}Q_{\kappa}(x,h(x,1)/\tau)$.
At a point over $\sigma(S)$ the equation for the second divisor
already belongs to the ideal generated by these two equations.
In fact, writing $h=h(x,1)$, we have
\begin{equation*}
 F_\kappa(x,1)-\tau^{L_\kappa}Q_\kappa(x,Y)
 =\sum_{v=0}^{L_\kappa}\tau^{L_\kappa-v}Q_{\kappa,v}(x)
   \big(h^v-(\tau Y)^v\big)\in(h-\tau Y),
\end{equation*}
and the first factor is a unit there. The Jacobian determinant
in $x,Y$ at that point is, up to sign,
\begin{equation*}
 h_T(x_\nu,1)(Q_{\kappa})_X(x_\nu,Y)\ne0 .
\end{equation*}
Here $x_\nu$ is a simple zero of $h$ and belongs to $W$.
Removing the image of the non\'etale locus, we obtain a
finite \'etale scheme over $E$ for each $\kappa$. The sum of the
direct images of $\Lambda$ is a lisse sheaf $\mathcal W$
on $E$ with
\begin{equation*}
 \sigma^*\mathcal W=\bigoplus_{\nu=1}^R x_\nu^*\cE .
\end{equation*}

On the lift $h(x,1)=H_0(x,1)\prod_\nu(x-x_\nu)$
and $H_0(x,1)$ is a unit along the second divisor. Thus the
equation $h(x,1)=0$ cuts it down to the disjoint graphs
$x=x_\nu$, with the additional equation $Q_{\kappa}(x_\nu,Y)=0$
on each graph.

\smallskip
\noindent\emph{The factors over the bad points.}
Put $G=\prod_{\kappa}G_{\kappa}$. The coefficients of $h_0$ can be
replaced by those of $P_0(z)=h_0(1+\alpha z,z)$, an arbitrary
polynomial of degree $<D$. Divide by $G$ to write
\begin{equation*}
 P_0=G V_0+r_0,\qquad \deg V_0<D-\delta,\qquad\deg r_0<\delta .
\end{equation*}
For varying monic $G_{\kappa}$ this is a polynomial change of
coordinates in both directions. In \eqref{eq:badfactor}
we may replace $h(1+\alpha z,z)$ by
$\tau(1+\alpha z)^D+zr_0$ since the difference $zGV_0$ is divisible by every $G_\kappa$.
This identity holds over the coefficient ring, so the coefficients
of all the remainders are unchanged.
Thus none of the equations involves $V_0$. In particular
this argument allows distinct components to have a common
root of any multiplicity.

Let $Y_0$ be the scheme of $(\tau,(G_{\kappa})_{\kappa},r_0)$ cut out by
the resulting divisibilities. Then $E$ is an open subset of
$Y_0\times\A^{D-\delta}$, the open conditions including the
deletion of the vertex of the cone. The projection
$\beta:E\to Y_0$ is smooth. The composite $\beta\sigma$
is $\gamma\circ\lambda$, where $\gamma:\cJ\to Y_0$ is given by
\begin{equation*}
 \tau=0,\qquad G_{\kappa}=G_{\kappa}^0,\qquad
 r_0=H_0(1+\alpha z,z)\xi\bmod G^0\qquad(\xi\in \cJ).
\end{equation*}
The defining equations hold since $G_{\kappa}^0$ divides
$\overline A_{\kappa}(1+\alpha z,z)(zH_0(1+\alpha z,z))^{L_{\kappa}}$.

\smallskip
\noindent\emph{Restriction of the direct image.}
Let $j_E:E^\circ\hookrightarrow E$ and $j_0:Y_0^\circ\hookrightarrow Y_0$
be the open immersions defined by $\tau\ne0$. On $Y_0^\circ$
let $\mathcal U$ be the sum of the direct images of $\Lambda$
from the equations $G_{\kappa}(z)=0$. Its stalks have dimension
at most $\delta$. On $E^\circ$ proper base change for the
finite root maps gives, with $w$ and $\beta$ restricted to
these open sets,
\begin{equation*}
 w^*\mathcal V\simeq \mathcal W|_{E^\circ}\oplus\beta^*\mathcal U .
\end{equation*}
The maps used to restrict the direct image fit into the diagram
\begin{equation*}
 \begin{array}{ccccc}
 S&\xrightarrow{\ \sigma\ }& E &\xrightarrow{\ w\ }&\PP^D\\
 {\scriptstyle\lambda}\downarrow &&{\scriptstyle\beta}\downarrow\\
 \cJ&\xrightarrow{\ \gamma\ }&Y_0
 \end{array}
 \qquad w\sigma=u,\qquad \beta\sigma=\gamma\lambda .
\end{equation*}
The map $w$ is smooth since the punctured cone is a
$\mathbb G_m$ torsor over $\PP^D$ and $E$ is \'etale over
the cone. The map $\beta$ is the restriction of a projection
from a product with affine space. The two inverse images are
\begin{equation*}
 E^\circ=E\times_{\PP^D}\A^D\quad\text{via } w,
 \qquad E^\circ=E\times_{Y_0}Y_0^\circ\quad\text{via } \beta .
\end{equation*}
Smooth base change for $w$, the projection formula for the
exterior powers of $\mathcal W$ lisse on all of $E$, and
smooth base change for $\beta$ give
\begin{align*}
 w^*Rj_*\cH_K
 &\simeq R(j_E)_*\big({\textstyle\bigwedge^K}
                 (w^*\mathcal V)\big)\\
 &\simeq \bigoplus_{0\le l\le\min(K,\delta)}
  \big({\textstyle\bigwedge^{K-l}}\mathcal W\big)
    \otimes\beta^* R(j_0)_*\big({\textstyle\bigwedge^l}\mathcal U\big).
\end{align*}
For smooth base change see Laszlo and Olsson~\cite[Section 12.1]{LO}.
One can first apply smooth base change to the $\mathbb Z_\ell$
models given by finite direct images of constant sheaves and
their exterior powers, and then extend scalars to $\Lambda$.
Only ordinary pullback along $\sigma$ remains.
Taking the $i$th cohomology sheaf and expanding the exterior
power of
$\sigma^*\mathcal W$ gives the assertion with
$\cF=\gamma^*R^i(j_0)_*(\bigwedge^l\mathcal U)$.
\end{proof}

\subsection{Proof of Proposition~\ref{prop:vanish}}

By \eqref{eq:boundary} and the hypercohomology spectral sequence
it suffices to show
\begin{equation*}
 \hc^w(\partial,\iota^*R^ij_*\cH_K)=0
       \qquad(w+i>2D-h_\circ).
\end{equation*}
The boundary is proper and $2D-h_\circ+1>D+1$.
For $i\ge h_\circ$ the support estimate \eqref{eq:perverse}
gives $w+i\le2(D-i)+i\le2D-h_\circ$ for a nonzero term.
For $i<h_\circ$ we may use localization on the strata.
If $B\ge2h_\circ$, the dimension bound gives
$w+i\le2D-B+i\le2D-h_\circ$.

Suppose $i<h_\circ$ and $B<2h_\circ$. By \eqref{eq:budget},
\begin{equation}\label{eq:jetsize}
 \dim \cJ=LB+e\le (6/80+1/32)D/r <D/(9r)<d/100 .
\end{equation}
Fix a closed point of the space of moving bad points.
Choose a common finite field of definition for these points,
$\alpha$ and the roots of $G^0$. The Chinese remainder theorem
identifies $\cJ$ over this field with a product of the split
groups in Lemma~\ref{lem:detect}, one for each distinct root
of $G^0$. We use this model and allow the characters to be
taken over every finite extension of this field.

For every Lang twist on $\cJ$ we claim that
\begin{equation}\label{eq:van2}
 \hc^2\left(W',\bigwedge^{a'}\cE\otimes\lambda_0^*\cL_\chi\right)=0
       \qquad(g<a'\le L).
\end{equation}
The map $\lambda_0$ extends across all finite points outside
the support of $Z_*$. The pullback of the twist is lisse there.
The geometric fundamental group of $W'$ surjects onto that
of $W$. If $\rho_0$ and $\chi_0$ are the representations
on $\cE$ and the pulled back line, $\rho_0(\ker\chi_0)$ is
normal in $\operatorname{im}\rho_0$. It contains the inertia
images at all finite points outside the support of $Z_*$,
so it contains $(S_M)^g$ by Proposition~\ref{prop:inertia}
and \eqref{eq:jetsize}. The dual exterior power has a basis
indexed by $a'$-subsets with an ordering up to sign. If $a'>g$,
each subset contains two letters from one set of $M$.
Their transposition negates its basis vector and no other
subset maps to this subset. Its coefficient in an invariant
vector must vanish. Duality on $W'$ gives \eqref{eq:van2}.

In any summand from Lemma~\ref{lem:jets}, let $z_0$ count the
indices with $a_\nu>g$. Then
\begin{equation*}
 (L-g)z_0\ge K-(LB+e)-gR
  >(M-g)D-D/(9r)\ge (L-g)D/(2r),
\end{equation*}
since $M-g-(L-g)/(2r)\ge M/2-r+1/2\ge 1/2$.
By Lemma~\ref{lem:config} and \eqref{eq:van2} the upper
cohomological degree on this fiber is at most
$2R-D/(4r)+2(LB+e)$. Let $\pi_B$ denote the projection of
the labelled stratum to the space of moving bad points and
let $\mathcal B$ be the pullback of $\iota^*R^ij_*\cH_K$ to
this stratum. By compactly supported base change the stalks
of $R^v(\pi_B)_!\mathcal B$ vanish above this bound. It suffices to test closed points by constructibility.
The base has dimension at most $B/2$, so the Leray spectral
sequence for compact supports gives
\begin{equation*}
 w+i\le 2R-D/(4r)+2(LB+e)+B+i
 \le 2D-D/(4r)+2D/(9r)+h_\circ\le2D-h_\circ .
\end{equation*}
The last step uses $2h_\circ\le D/(36r)$. Passing to the
invariant summand for the labels and reassembling the strata
proves Proposition~\ref{prop:vanish}. \hfill$\square$

\section{The Betti number estimate and the divisor sum}\label{sec:betti}

Fix a nontrivial additive character $\psi_p:\F_p\to\Lambda^\times$
and put $\psi_q=\psi_p\circ\Tr_{\F_q/\F_p}$. For $K\ge1$ and
$C\in\M_K$ the polynomial Ramanujan sum gives
\begin{equation*}
 \sum_{\substack{\deg S<K\\(S,C)=1}}
       \psi_q\big([T^{K-1}]S\big)=\mu(C).
\end{equation*}
Carlitz~\cite{Carlitz} introduced the polynomial sum and
E.~Cohen~\cite{CohenE} generalized it. For the normalization
and evaluation take $G=1$ and $k=1$ in
Zheng~\cite[(1.8), (1.10) and (1.14)]{Zheng}. See also
Chen~\cite[Section 13, preceding (13.6)]{Chen}.
To see the identity directly, expand the coprimality condition.
The sum over multiples of each proper monic divisor vanishes. We need a version
for sheaves as $C$ varies. The linear phase will give the
sign on the squarefree locus and zero cohomology on its
complement.

Lichtman~\cite[proof of Proposition 1]{Lichtman} uses power
maps on the group of units to separate the rows of a Leray
spectral sequence. The additive twist below concentrates the
direct image with compact supports in one degree.
To keep the degrees of the equations bounded we introduce
the coefficients in a B\'ezout identity, following Sawin and
Shusterman~\cite[proof of Lemma B.10]{SSB} and Gou, Wang
and Xu~\cite[proof of Proposition 7.3]{GWX}.

\begin{lemma}\label{lem:betti}
Let $B_j(T)$ be monic of degrees $n_j$ with coefficients
in $\F_q[b_1,\ldots,b_D]$ of degree at most $L\ge2$.
Write $b=(b_1,\ldots,b_D)$.
Let $\mathcal V_j$ be the direct images of the constant sheaf
from their root schemes. With $1\le K_j\le n_j$, $K=\sum_jK_j$,
$n=\sum_j n_j$ and $N=D+n+3K-t$, we have
\begin{equation*}
 \sum_i\dim\hc^i\left(\A^D_k,\bigotimes_j
            \bigwedge^{K_j}\mathcal V_j\right)\le [2(L+1)]^N.
\end{equation*}
\end{lemma}

\begin{proof}
First take one polynomial and suppress $j$. Let $Y$ be the
space of $(b,C,E)$ where $C,E$ are monic of degrees $K,n-K$
and $CE=B$. Write $Y^0$ for the open set where $C$ is
squarefree and $\gamma:Y^0\to\A^D$ for the projection.
Ordering the roots of $C$ gives an $S_K$ torsor on $Y^0$.
Its sign sheaf satisfies
\begin{equation}\label{eq:sign}
 R\gamma_!\mathcal L_{\sgn}\simeq\bigwedge^K\mathcal V.
\end{equation}
This is the alternating summand construction of Das and
Howe~\cite[Proposition 7.2.5]{DH} for a finite root scheme.
They attribute the corresponding formula for the cohomology
of a configuration space to O.~Banerjee~\cite[Corollary 7.2.6]{DH}.
We spell out the argument since $C$ and $E$ may have common
roots. The $K$-fold fiber product of the root scheme is
finite with direct image $\mathcal V^{\otimes K}$.
The alternating projector kills the direct image from the
closed subset of tuples with a repetition, since the stabilizer
of each such tuple contains a transposition. By localization
with compact supports we can take the alternating summand on
the complementary open set. There the ordered roots determine
$C$ as the product of the linear factors. The factors are
pairwise comaximal, so their product divides $B$ and $E$ is
determined by monic division. This identifies the open set
with the ordering torsor, proving \eqref{eq:sign}.

Over $Y$ take the affine scheme $X$ given by
\begin{equation*}
 Su+vC=1,\qquad
 \deg S,\deg u<K,\quad\deg v<K-1,
 \qquad \varphi=[T^{K-1}]S .
\end{equation*}
Here $v=0$ for $K=1$. This scheme represents the units $S$
modulo $C$. The inverse $u$ and the quotient $v$ are unique
and regular on the unit locus, by matrix inversion in the
free algebra and monic division. Let $\rho:X\to Y$ be the
projection. For the Artin--Schreier sheaf $\cL_{\psi_p}$ on
$\A^1$ associated with $\psi_p$ we write
$\cL_{\psi_p}(\varphi)=\varphi^*\cL_{\psi_p}$.

If a geometric fiber has a repeated root $\beta$ of $C$, put
$G=C/(T-\beta)$. Then $C\mid G^2$ and $[T^{K-1}]G=1$.
Translation by any multiple $\xi G$ with $\xi\in k$ preserves
the units since $G$ is nilpotent modulo $C$. The fiber is
the product of its section $\varphi=0$ and an affine line,
via $(S_0,\xi)\mapsto S_0+\xi G$, with phase $\xi$.
The twisted cohomology with compact supports vanishes.
The direct image of $\Lambda$ by $x\mapsto x^p-x$
on the affine line is the sum of the Artin--Schreier sheaves
for the characters of $\F_p$. The trivial summand already
accounts for all the compactly supported cohomology of the
source, so $R\Gamma_c(\A^1_k,\cL_{\psi_p})=0$.
Thus $R\rho_!\cL_{\psi_p}(\varphi)$ vanishes off $Y^0$ by
base change for compact supports.

On the ordering torsor over $Y^0$, take coordinates
$w_\beta=S(\beta)/C'(\beta)$ at the roots of $C$. This gives
a product with $\mathbb G_m^K$ and interpolation gives
$\varphi=\sum_\beta w_\beta$. Localization at zero gives
\begin{equation*}
 R\Gamma_c(\mathbb G_{m,k},\cL_{\psi_p}(x))\simeq\Lambda[-1].
\end{equation*}
By K\"unneth we obtain a constant line in degree $K$ over
this torsor.
Permuting two coordinates exchanges two factors of degree one
and acts by $-1$, also when $p=2$ since $\Lambda$ has
characteristic zero. Descent along the torsor and localization
on $Y$ identify $R\rho_!\cL_{\psi_p}(\varphi)$ geometrically with
the extension by zero of $\cL_{\sgn}[-K]$. By \eqref{eq:sign}
the direct image with compact supports from $X$ to $\A^D$
is $(\bigwedge^K\mathcal V)[-K]$.

For the tuple let $X$ denote the fiber product of the schemes
just constructed over $\A^D$ and $\varphi$ the sum of their
phases. Base change for compact supports and the projection
formula give the tensor product of the preceding direct images,
with total shift $[-K]$.

The affine scheme $X$ has $N=D+n+3K-t$ coordinates. For each
$j$ the equations $C_jE_j=B_j$ and $S_ju_j+v_jC_j=1$ give
$n_j$ and $2K_j-1$ coefficient equations, all of degree at most
$L$. Their total number is $c=n+2K-t$. Over every geometric
$b$ there are finitely many divisor choices. For each choice the
units form an open set in $\A^K$. Hence $\dim X\le D+K=N-c$.
Krull's height theorem gives the reverse inequality for
each irreducible component. Thus the given equations define a
complete intersection. Passage to the reduction does not change
\'etale cohomology. Applying Wan and Zhang~\cite[Theorem 1.3.10(iii)
and Corollary 5.3.4(iii)]{WZ} to these equations and the linear
phase $\varphi$, we obtain
\begin{equation*}
 \sum_i\dim\hc^i(X_k,\cL_{\psi_p}(\varphi))
 \le\binom{N}{c}(L+1)^N\le [2(L+1)]^N.
\end{equation*}
The shift does not affect the sum of the dimensions.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:div}]
For each retained $a$ apply Lemma~\ref{lem:betti} with
$B_j=Q_j(T,b)/b_j^*$. Its coefficients have degree at most
$L_j\le L$ in the coefficients of $b$.
Since $D\le d/(2r)$ and $n\le (r+1/(100r^2))d$, we have
\begin{equation*}
 N\le D+4n\le (9/2)rd,\qquad
 2(L+1)\le 6r^2+2 .
\end{equation*}
By Proposition~\ref{prop:vanish} the direct summand
$\cH_{\bK}$ has no compactly supported cohomology above
$2D-h_\circ+1$. As observed in Section~\ref{sec:root},
$\cH_{\bK}$ is mixed of weights at most zero. Hence by
Deligne~\cite[Corollary 3.3.4]{WeilII} every Frobenius eigenvalue
on these cohomology groups has absolute value at
most $q^{D-(h_\circ-1)/2}$. The trace formula, \eqref{eq:trace}
and Lemma~\ref{lem:betti} bound the contribution of this $a$
by $(6r^2+2)^{9rd/2}q^{D-(h_\circ-1)/2}$.
For a discarded $a$ use $2^n q^D$, by counting squarefree
divisors of the $t$ polynomials separately. Summing by
Proposition~\ref{prop:inertia} gives
\begin{equation*}
 |M_{\bK}|\ll_g q^d
  \left((6r^2+2)^{9rd/2}q^{-(h_\circ-1)/2}
         +2^n q^{-d/(64r)}\right).
\end{equation*}
Since $M\le3r$, we have $(h_\circ-1)/2\ge d/(480r^4)-2$.
By $q\ge(6r^2+2)^{6000r^5}$, the first term in parentheses
saves at least
\begin{equation*}
 \left(\frac1{480}-\frac9{12000}\right)\frac{d}{r^4}-2
 =\frac{d}{750r^4}-2
\end{equation*}
in the exponent of $q$. For the other term use
\begin{equation*}
 \frac1{64r}-\frac{r+1}{\log_2q}
 \ge \frac1{64r}-\frac{r+1}{6000r^5}>\frac1{750r^4}.
\end{equation*}
The margin $1/750-1/800=1/12000$ absorbs the constant $2$
in the first estimate for large $d$ independently of $q$.
\end{proof}

For use in Section~\ref{sec:infty} we relax the first inequality
in \eqref{eq:regular}. Under the remaining hypotheses of
Theorem~\ref{thm:div}, the preceding proof gives
\begin{equation}\label{eq:reserve}
 |M_{\bK}|\ll_g q^{d-d/(750r^4)+2}
 \qquad\text{if}\qquad \Delta\le\frac{d}{90r^2}.
\end{equation}
To check the change in $\Delta$, note that $n\le(r+1)d$
in Section~\ref{sec:change} and $D+4n\le(9/2)rd$ here still hold.
In Section~\ref{sec:root} the bound for $e$ in \eqref{eq:budget}
is used only in \eqref{eq:jetsize}. For $B<2h_\circ$ we obtain
the required inequality directly from $e=\Delta+gs$ and $M\le3r$,
\begin{equation*}
 LB+e\le\left(\frac6{80}+\frac3{90}\right)\frac D r+O_g(1)
 <\frac{D}{9r}<\frac d{100}
\end{equation*}
for sufficiently large $d$, since $13/120<1/9$.

\section{The main term for prescribed degrees}\label{sec:main}

For constant coefficients Pollack~\cite[Appendix, Lemma 7]{PollackH}
compares the singular series with a product over the fields
obtained by adjoining the roots. His calculation groups
primes by degree. For a quadratic polynomial Sawin and
Shusterman~\cite[Proposition 6.7]{SS} recover the singular
series by differentiating a generating function. We use a
variable for each polynomial. We keep track of the full
constant fields in comparing the derivatives with the
product taken in order of degree.

\subsection{The singular series}

Throughout this section $q\ge q_0(g)$ and $d$ is sufficiently
large in terms of $g$. Call a finite prime bad if it divides
the leading coefficient or the discriminant of $P$ in $Z$.
The sum of the degrees of the bad primes is $O_g(d)$ whenever
$n\le(g+1)d$. Write $\cS_{\le u}(\mathbf P)$ for the product defining
$\cS(\mathbf P)$ restricted to $\deg\pi\le u$.

For a nonempty subset $I$ of $\{1,\ldots,t\}$ let $\rho_I(\pi)$
be the number of common roots modulo $\pi$ of the $P_j$ for
$j\in I$. Write $\mathbf z=(z_1,\ldots,z_t)$ and
$\mathbf1=(1,\ldots,1)$. Define, initially for $|z_j|<1$,
\begin{equation}\label{eq:joint}
 \mathcal A(\mathbf z)=
 \prod_\pi\left(1+\frac1{|\pi|}
    \sum_{\varnothing\ne I\subseteq\{1,\ldots,t\}}
       (-1)^{|I|}\rho_I(\pi)\prod_{j\in I}z_j^{\deg\pi}\right).
\end{equation}
Write $\cA_\pi$ for the factor at $\pi$, and put
$\alpha=1/(4r)$ and $R_0=q^\alpha$.

\begin{lemma}\label{lem:series}
Suppose that the $P_j$ are primitive over $\F_q[T]$ and
irreducible over $\F_q(T)$, and that $n\le(g+1)d$. Write
$q^{c_j}$ for the size of the full constant field of the
extension obtained by adjoining a root of $P_j$ to $\F_q(T)$.
Then $\cS(\mathbf P)$ converges to a positive number,
$|\log\cS(\mathbf P)|\ll_g 1+\log\log d$, and for integers $u\ge1$,
\begin{equation*}
 \log\frac{\cS_{\le u}(\mathbf P)}{\cS(\mathbf P)}
 =\sum_j\left(H_u-H_{\lfloor u/c_j\rfloor}-\log c_j\right)
  +O_g\left(\frac{d q^{-(u+1)/2}}{u+1}\right),
 \qquad H_v=\sum_{m=1}^v\frac1m .
\end{equation*}
On a neighborhood of $|z_j|\le R_0$ we have
\begin{equation}\label{eq:series}
 \cA(\mathbf z)=\exp(G(\mathbf z))\prod_j(1-z_j^{c_j}),
 \qquad \cS(\mathbf P)=\exp(G(\mathbf1))\prod_j c_j ,
\end{equation}
where $G$ is holomorphic and
$\sup_{|z_j|\le R_0}|G(\mathbf z)|\ll_g d^{1/4}$.
\end{lemma}

\begin{proof}
Let $\rho_j=\rho_{\{j\}}$ and let $\mathbf 1_{c_j\mid m}$ be
the indicator of $c_j\mid m$. We first show that
\begin{align}
 m q^{-m}\sum_{\deg\pi=m}(1-\rho_j(\pi))
  &=1-c_j\mathbf 1_{c_j\mid m}+\epsilon_{jm},\label{eq:rootcount}\\
 |\epsilon_{jm}|&\ll_g \min(1,dq^{-m/2}).\notag
\end{align}
Fix $j$, take a root $\theta$ of $P_j$ and write
$F_j=\F_q(T,\theta)$, $Q'=q^{c_j}$. Let $X_j$ be the smooth
projective curve of $F_j$ over $\F_{Q'}$, of genus $\gamma_j$.
Then $c_j\mid g_j$ and $a=[F_j:\F_{Q'}(T)]=g_j/c_j$.
The degree $b$ of the pole divisor of $\theta$ over $\F_{Q'}$
is at most $n_j$.
For nonconstant $\theta$ we have
$b=[F_j:\F_{Q'}(\theta)]\le\deg_T P_j$ by the equation
for $T$ over $\F_{Q'}(\theta)$. For constant $\theta$ we
have $a=1$, $b=0$. For large integers $w$ the $(w+1)a$
linearly independent functions $T^i\theta^v$ with
$0\le i\le w$ and $0\le v<a$ have poles bounded by
$w(T)_\infty+(a-1)(\theta)_\infty$. Riemann--Roch~\cite{Sticht} gives
\begin{equation*}
 (w+1)a\le wa+(a-1)b+1-\gamma_j,\qquad
 \gamma_j\le(a-1)(b-1)\ll_g d .
\end{equation*}

Regard $X_j$ as a scheme over $\F_q$ by composition with
$\operatorname{Spec}\F_{Q'}\to\operatorname{Spec}\F_q$.
There are no $\F_{q^m}$ points unless $c_j\mid m$.
Otherwise the $c_j$ embeddings of $\F_{Q'}$ into $\F_{q^m}$
give conjugate curves with equal point counts. The Weil
bound~\cite{Sticht} therefore gives
\begin{equation*}
 \#X_j(\F_{q^m})=c_j\mathbf 1_{c_j\mid m}q^m+O_g(dq^{m/2}).
\end{equation*}
At a good prime $\pi$ the equation for $\theta$, divided by
its leading coefficient, gives a finite \'etale algebra over
the discrete valuation ring. This algebra is normal, so
$\rho_j(\pi)$ counts the places of relative residue degree one.
If $\deg\pi=m$, the fiber over this closed point thus contributes
$m\rho_j(\pi)$ to the point count. The bad primes and infinity
account for $O_g(d)$ points. The good primes whose degrees are
proper divisors of $m$ contribute $O_g(\sum_{h\le m/2}q^h)=O_g(q^{m/2})$.
Using $m\#\{\pi\mid\deg\pi=m\}=q^m+O(q^{m/2})$ and the trivial
bound $\rho_j(\pi)\le g_j$ gives \eqref{eq:rootcount}.

For $m=\deg\pi$ take the branch of the logarithm vanishing
at the origin and put
\begin{equation*}
 R_\pi(\mathbf z)=
 \log\frac{\cA_\pi(\mathbf z)}{\prod_j(1-(z_j/q)^m)}
   -\sum_j(1-\rho_j(\pi))(z_j/q)^m .
\end{equation*}
On $|z_j|\le R_0$ we have
\begin{equation*}
 |\cA_\pi(\mathbf z)-1|
 \le g(2^t-1)|\pi|^{-1+t\alpha}<1/2 .
\end{equation*}
At good primes the root sets are disjoint, so only singletons
occur in \eqref{eq:joint}. Thus
\begin{equation*}
 |R_\pi(\mathbf z)|\ll_g
 \begin{cases}
 |\pi|^{-2+2\alpha}&\text{if $\pi$ is good},\\
 |\pi|^{-1+t\alpha}&\text{if $\pi$ is bad}.
 \end{cases}
\end{equation*}
At $\mathbf z=\mathbf1$ the bounds hold with $\alpha$ replaced by
zero. Put
\begin{equation*}
 G(\mathbf z)=\sum_\pi R_\pi(\mathbf z)
       +\sum_j\sum_{m\ge1}\epsilon_{jm}\frac{z_j^m}{m}.
\end{equation*}
Both series converge absolutely even on a slightly larger
polydisc. Since $t\alpha\le1/4$, the sum over bad primes is
\begin{equation*}
 \ll_g \sum_{m\le m_0}q^{m/4}/m+dq^{-3(m_0+1)/4}
 \ll_g d^{1/4},\qquad m_0=\lfloor\log_q d\rfloor .
\end{equation*}
For the second series \eqref{eq:rootcount} gives
\begin{equation*}
 \sum_j\sum_{m\ge1}|\epsilon_{jm}|R_0^m/m\ll_g\sum_{m\ge1}
  \frac{\min(q^{\alpha m},dq^{-(1/2-\alpha)m})}{m}
 \ll_g d^{2\alpha},
\end{equation*}
on splitting at $\lfloor2\log_q d\rfloor$. Both initial
ranges may be empty. At $\mathbf1$ the same splits with
$\alpha=0$ give $|G(\mathbf1)|\ll_g 1+\log\log d$.

For $|z_j|<1$ use $\prod_\pi(1-(z_j/q)^{\deg\pi})=1-z_j$ and
\begin{equation*}
 \sum_{m\ge1}(1-c_j\mathbf 1_{c_j\mid m})\frac{z_j^m}{m}
    =\log\frac{1-z_j^{c_j}}{1-z_j}.
\end{equation*}
This proves the first identity in \eqref{eq:series} and supplies
the continuation. At $\mathbf1$, inclusion and exclusion give
$\cA_\pi(\mathbf1)=1-\rho(\pi)/|\pi|$. Summing the logarithms
through degree $u$ gives
\begin{equation*}
 \log\cS_{\le u}(\mathbf P)=G(\mathbf1)+\sum_j(H_u-H_{\lfloor u/c_j\rfloor})
 -\sum_{\deg\pi>u} R_\pi(\mathbf1)
 -\sum_j\sum_{m>u}\frac{\epsilon_{jm}}m .
\end{equation*}
The good primes in the tail contribute $O_g(q^{-u-1}/(u+1))$.
There are $O_g(d/(u+1))$ bad primes in the tail, each contributing
$O_g(q^{-u-1})$. The last sum is $O_g(dq^{-(u+1)/2}/(u+1))$
by \eqref{eq:rootcount}. Since $H_u-H_{\lfloor u/c_j\rfloor}$
tends to $\log c_j$, the remaining assertions follow.
\end{proof}

\subsection{Proper powers}

Both the prime value formula and the mixed sums require us to
remove higher powers of primes. For this estimate $P_j$ may
again be reducible.

\begin{lemma}\label{lem:powers}
Assume \eqref{eq:regular}. For each $j$ the number of
$f\in\M_d$ with $P_j(f)=\xi\pi^a$ for some $\xi\in\F_q^\times$,
monic prime $\pi$ and $a\ge2$ is $O_g(q^{3d/4})$.
\end{lemma}

\begin{proof}
If $P_j(f)=\xi\pi^a$ with $a\ge2$, the leading scalar is
$b_j^*$ and $a$ is determined by $n_j$ and $\deg\pi$.
Each bad prime then gives at most $g_j$ arguments by the
degree of the equation over $\F_q(T)$. This accounts for
$O_g(d)$ arguments. For every other prime the polynomial
$\pi^{\lfloor a/2\rfloor}$ has degree at least $n_j/3$.
Over $k$ choose a monic divisor of it of degree $\lfloor d/3\rfloor$,
allowing repetitions. Apply Lemma~\ref{lem:square} to
$P_j(T,T^d+Z)$ with $m=d$, $N=n_j$ and $J=\lfloor d/3\rfloor$.
Off the bad primes translation preserves the simple roots.
The number of remaining arguments for this $j$ is at most
\begin{equation*}
 r^{n_j+1}q^{d-\lfloor d/3\rfloor}\ll_g q^{3d/4}
\end{equation*}
since $(n_j+1)\log_q r\le (r+2)d\log_2 r/(6000r^5)<d/24$.
\end{proof}

\subsection{The count for fixed degrees}

Under \eqref{eq:regular} the integrand at infinity is
$1/\prod_j n_j$. For the subdivision in Section~\ref{sec:infty}
we retain the saving $\eta_0=1/(900r^4)$.

\begin{proposition}\label{prop:regular}
Assume \eqref{eq:regular} and suppose that all $P_j$ are
primitive over $\F_q[T]$ and irreducible over $\F_q(T)$.
Then
\begin{align*}
 \sum_{f\in\M_d}\prod_j\Lambda_q(P_j(f))
   &=\cS(\mathbf P)q^d+O_g(q^{(1-\eta_0)d}),\\
 \#\{f\in\M_d\mid P_j(f)\text{ irreducible for all }j\}
   &=\frac{\cS(\mathbf P)q^d+O_g(q^{(1-\eta_0)d})}
           {\prod_j n_j}.
\end{align*}
\end{proposition}

\begin{proof}
We use the divisor expansion of Sawin and
Shusterman~\cite[(8.5)--(8.6)]{SS} in each variable.
For a nonconstant $F$, summing over monic divisors gives
$\Lambda_q(F)=-\sum_{C\mid F}\mu(C)\deg C$ by inversion.
All $P_j(f)$ have positive degrees $n_j$ by \eqref{eq:regular}.
We therefore have
\begin{equation*}
 \sum_{f\in\M_d}\prod_j\Lambda_q(P_j(f))
 =(-1)^t\sum_{1\le K_j\le n_j} K_1\cdots K_t M_{\bK}.
\end{equation*}
There are $O_g(d^t)$ tuples of degrees, each with weight
$O_g(d^t)$. Thus Theorem~\ref{thm:div} bounds the part $K>d$
by
$O_g(d^{2t}q^{(1-1/(800r^4))d})=O_g(q^{(1-\eta_0)d})$.

Write $[\mathbf z^{\bK}]$ for the coefficient of
$z_1^{K_1}\cdots z_t^{K_t}$. For $K\le d$ we have
\begin{equation*}
 M_{\bK}=q^d[\mathbf z^{\bK}]\cA(\mathbf z).
\end{equation*}
The degree of the least common multiple of the squarefree
$C_j$ is at most $K$. Monic $f$ of degree $d$ run uniformly
over the residues modulo this least common multiple. A prime
occurring precisely in the divisors indexed by $I$ therefore
imposes density $\rho_I(\pi)/|\pi|$.
Since $n_j\ge d$ for all $j$, the part with $K\le d$
is $(-1)^tq^d$ times the mixed derivative
$\partial_{z_1}\cdots\partial_{z_t}$ at $\mathbf 1$ of the
Taylor polynomial of total degree $d$ at the origin.

By \eqref{eq:series} in Lemma~\ref{lem:series},
\begin{equation*}
 (-1)^t\partial_{z_1}\cdots\partial_{z_t}\cA(\mathbf 1)
 =\exp(G(\mathbf1))\prod_jc_j=\cS(\mathbf P).
\end{equation*}
On $|z_j|\le R_0$ we have
\begin{equation*}
 |\cA(\mathbf z)|\le q^{\alpha g}\exp(O_g(d^{1/4})),
\end{equation*}
where we used $\sum_j c_j\le g$ in the factors $1-z_j^{c_j}$.
By Cauchy's inequality the tail of the mixed derivative,
including $q^d$, is at most
\begin{equation*}
 q^{d-\alpha(d+1-g)}d^{2t}\exp(O_g(d^{1/4})).
\end{equation*}
At degree $l>d$ there are $O_g(l^{t-1})$ monomials
and differentiation costs at most $l^t$. Since $R_0\ge2$, the sum over $l>d$ is
bounded by a constant depending only on $g$ times the first
bound at $l=d+1$. As $\alpha>\eta_0$, this proves the first formula.

By Lemma~\ref{lem:powers}, removing the arguments for which
some value is a proper prime power up to a scalar costs
$O_g(d^t q^{3d/4})$. The remaining nonzero terms have weight
$\prod_j n_j$. This proves the second formula.
\end{proof}

\section{Proofs of the main theorems}\label{sec:infty}

We now allow $\deg P_j(T,T^d)<n_j$. We follow the subdivision
according to distances from the roots used by Sawin and
Shusterman~\cite[Lemma 4.14 and (4.94)--(4.98)]{SS}.
We keep track of the change in the weighted degrees of all
the polynomials as we fix successive coefficients.

\begin{lemma}\label{lem:balls}
For $0\le l<d$ put $D'=d-l$. Partition $\Omega_d$ by the
polynomials $H$ formed by keeping the coefficients of $T^d$
down through $T^{D'}$. The part with prefix $H$ is
$\{x\mid |x-H|<q^{D'}\}$. Write
\begin{equation*}
 P'_j(T,Z)=P_j(T,H-T^{D'}+Z),\qquad
 n'_j=\max_i(\deg_T[Z^i]P'_j+iD').
\end{equation*}
Then $n_j-g_j l\le n'_j\le n_j$. In all but at most $g$
parts we have simultaneously for every $j$
\begin{equation*}
 [T^{n'_j}]P'_j(T,T^{D'})\ne0,\qquad
 |P_j(T,x)|=q^{n'_j}\quad (|x-H|<q^{D'}).
\end{equation*}
\end{lemma}

\begin{proof}
Translation by $H-T^{D'}$ of degree at most $d$ preserves
the maximum weighted degree at weight $d$, by applying the
same inequality to the inverse translation. Decreasing the
weight by $l$ costs at most $g_j l$. Factor $P_j$ over an
algebraic closure of $\F_q((T^{-1}))$ with the extended
absolute value. Multiplicativity of the Gauss norm gives
\begin{align*}
 q^{n'_j}
 &=|a_{j,g_j}|\prod_{\theta}
       \max(q^{D'},|\theta-H+T^{D'}|)\\
 &=|a_{j,g_j}|\prod_{\theta}\max(q^{D'},|\theta-H|),
\end{align*}
where $\theta$ runs over the roots of $P_j$. For the first
identity apply the coefficient norm to $P'_j(T,T^{D'}Y)$.
Its multiplicativity follows by reducing the product of
two polynomials normalized to have norm one.
Thus $|P_j(T,H)|=q^{n'_j}$ exactly when the open ball about
$H$ of radius $q^{D'}$ contains no root of $P_j$. In this case
each distance to a root is constant on the ball. The open
balls for distinct $H$ are disjoint even in the algebraic
closure, so at most $g$ contain a root of any component.
\end{proof}

\begin{proof}[Proof of the remark following Theorem~\ref{thm:div}]
Suppose that $\Delta\le d/(100r^2)$ and $K>d$, with no
assumption on the $b_j^*$. Take
$l=\lfloor d/(400r^4)\rfloor$ and $D'=d-l$ in Lemma~\ref{lem:balls}.
In each of the $q^l$ parts write $f=H-T^{D'}+f'$ with
$f'\in\M_{D'}$. Translation preserves the distinctness of the
roots of the product, and
\begin{equation*}
 \sum_j n'_j-gD'\le\Delta+gl
 \le\left(\frac1{100}+\frac1{400r}\right)\frac d{r^2}
 \le\frac{D'}{90r^2}.
\end{equation*}
On each part satisfying the conclusion of Lemma~\ref{lem:balls},
the sum is zero if any $K_j>n'_j$. Otherwise \eqref{eq:reserve}
applies since $K>D'$. The total contribution of these parts is
\begin{equation*}
 \ll_g q^{l+D'-D'/(750r^4)+2}\ll_g q^{d-d/(800r^4)},
\end{equation*}
since $D'/d\ge1-1/(400r^4)>15/16$ and $d$ is sufficiently large.

For a nonzero value $P_j(f)$ the inner sum in $M_{\bK}$ is
bounded in absolute value by $2^{n_j}$. Every monic polynomial
divides zero, so for $P_j(f)=0$ the sum equals $-q$ if $K_j=1$
and zero otherwise, by
\begin{equation*}
 \sum_{m\ge0}u^m\sum_{C\in\M_m}\mu(C)=1-qu .
\end{equation*}
There are at most $g$ remaining parts. Their total contribution is bounded by
$gq^{D'+g}2^n$. This is $\ll_g q^{d-d/(800r^4)}$, since
$n\log_q2\le (r+1)d/(6000r^5)\le d/(4500r^4)$ and
$1/400-1/4500>1/800$.
\end{proof}

For the proofs of Theorems~\ref{thm:main} and~\ref{thm:mixed},
assume \eqref{eq:params}. A part of depth $l$ in
Lemma~\ref{lem:balls} has measure $q^{-l}$ and contains
$q^{d-l}$ elements of $\M_d$. Start at depth zero and stop
on every part containing no root in the extended ball.
Subdivide only the other parts, to a maximum depth
\begin{equation*}
 l_0=\lfloor d/(320r^3)\rfloor.
\end{equation*}
There are at most $gq$ new parts at each positive depth and
the total measure still unresolved at depth $l$ is at most
$gq^{-l}$. Each stopped part at depth $l\le l_0$ has the
parametrization $f=H-T^{D'}+f'$ with $f'\in\M_{D'}$.
Translation preserves the distinct root condition, primitivity
when present, irreducibility over $\F_q(T)$ when present, and
all finite root counts. Moreover
\begin{equation*}
 \sum_j(n'_j-g_jD')\le\Delta+gl
 \le \frac{3d}{320r^2}\le\frac{D'}{100r^2}.
\end{equation*}
Hence the translated tuple satisfies \eqref{eq:regular} at
degree $D'$.

We record the total cost of an error $O_g(q^{(1-\eta_0)D'})$
on each stopped part. Their sum is
\begin{equation}\label{eq:accum}
 \ll_g q^{(1-\eta_0)d}
  \left(1+gq\sum_{l\ge1}q^{-(1-\eta_0)l}\right)
 \ll_g q^{(1-\eta_0)d+\eta_0}\ll_g q^{(1-\eta)d}.
\end{equation}
In the last step $(\eta_0-\eta)d\ge\eta_0$ for large $d$.
Since $D'\ge d/2$, a factor $(D')^{-v}$ in each error gives a factor
$O_g(d^{-v})$ in \eqref{eq:accum} for $0\le v\le t$.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By $n\le(g+1)d$, Lemma~\ref{lem:series} gives the assertions
about $\cS(\mathbf P)$. Apply Proposition~\ref{prop:regular}
to the translated tuple on each stopped part. In the weighted
sum its main term divided by $q^d\cS(\mathbf P)$ is the
measure of the part. In the unweighted count the same
division gives the integral over the part, since the
integrand there is $1/\prod_j n'_j$. The errors are bounded
by \eqref{eq:accum} with $v=0,t$, respectively.

On the unresolved parts, including arguments with a zero or
constant value, the product of the weights is at most $n^t$,
and the indicator and the integrand are at most one. Their
total contribution to the weighted error or to $d^t$ times
the unweighted error is
\begin{equation*}
 \ll_g (1+\cS(\mathbf P))d^t q^{d-l_0}
 \ll_g q^{(1-\eta)d},
\end{equation*}
since $1/(320r^3)>\eta$. This proves both formulas.

Finally on every stopped part the ratio
$\prod_j n_j/\prod_j n'_j$ lies between $1$ and
$(1-l/d)^{-t}=1+O_g(l/d)$ by Lemma~\ref{lem:balls}.
The sum of the depths weighted by their measures is bounded
by $1+\sum_{l\ge1}gq^{-l}$. The unresolved part costs at
most $O_g(d^t q^{-l_0})$ in the normalized integral.
This proves the estimate for $I_d(\mathbf P)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:mixed}]
On a stopped part take $K_i=n'_i$ for $i\in I$. There is
exactly one monic divisor of this degree and its M\"obius
function is $\mu(P_i(f))$. For $j\in J$ expand
$\Lambda_q(P_j(f))$ by inversion as in the proof of
Proposition~\ref{prop:regular}. Each term has $K_j\ge1$.
Thus
\begin{equation*}
 K\ge \sum_{i\in I}g_i D'+|J| .
\end{equation*}
Since $I$ is nonempty, $K>D'$ unless $g=1$ and $n'_1=D'$.
In that case $I=\{1\}$ and $P'_1(T,Z)=aZ+B(T)$ with
$a\in\F_q^\times$ and $\deg B\le D'$. The common leading
coefficient of its values is $c=a+[T^{D'}]B\ne0$. The map
$f'\mapsto(af'+B)/c$ is a bijection of $\M_{D'}$ onto itself.
The M\"obius sum therefore vanishes since $D'\ge2$.

In all other cases the sum of the absolute values of the
coefficients after inversion is $O_g((D')^{2|J|})$. Hence by
Theorem~\ref{thm:div} the first sum on the part is
\begin{equation*}
 \ll_g (D')^{2|J|}q^{(1-1/(800r^4))D'}
 \ll_g q^{(1-\eta_0)D'} .
\end{equation*}
For the second sum remove the proper prime powers among the
values with $j\in J$ by Lemma~\ref{lem:powers}, at a cost
$O_g((D')^{|J|}q^{3D'/4})$ in the first sum. Then divide by
$\prod_{j\in J}n'_j\ge(D')^{|J|}$. Summing by \eqref{eq:accum}
gives both bounds on the stopped parts. On the remaining
parts the first sum and $d^{|J|}$ times the second are
$O_g(d^{|J|}q^{d-l_0})$, which suffices.
\end{proof}

\section*{AI USE DECLARATION}

The authors formulated the research questions. Generative AI was
used interactively in the subsequent mathematical exploration,
including the development, testing, and refinement of parts of
the construction and proof. It also assisted in drafting the
manuscript.

\begingroup\small
\setlength{\bibsep}{0.9pt plus 0.5pt}
\linespread{1.01}\selectfont

\endgroup
\end{document}